\documentclass[10pt,letterpaper]{article}

\usepackage[top=0.68in,bottom=0.68in,left=0.76in,right=0.76in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{multirow}
\usepackage{array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black,
  pdftitle={Dealerless Sub-Bit-Per-Gate Private Three-Party Computation, Diagonal Polarization, and Exact Parity-Coded Database Intersection},
  pdfauthor={Jouni Helminen}]{hyperref}

\definecolor{navy}{HTML}{1B365D}
\definecolor{tealc}{HTML}{0E7C7B}
\definecolor{amberc}{HTML}{D97706}
\definecolor{crimsonc}{HTML}{B91C1C}
\definecolor{slatec}{HTML}{475569}
\definecolor{softbg}{HTML}{F8FAFC}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\GF}{\mathrm{GF}}
\newcommand{\CLMUL}{\mathrm{CLMUL}}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\AND}{\mathrm{AND}}
\newcommand{\Adv}{\mathsf{Adv}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Phioff}{\Phi_{\mathrm{off}}}
\newcommand{\Phidiag}{\Phi_{\mathrm{diag}}}
\newcommand{\bxor}{\oplus}
\newcommand{\band}{\wedge}

\title{%
  \vspace{-1.4em}
  \rule{\linewidth}{1.5pt}\\[0.55em]
  \textbf{\Large Dealerless Sub-Bit-Per-Gate Private Three-Party Computation,\\
  Diagonal Polarization, and Exact Parity-Coded Database Intersection}\\[0.30em]
  \rule{\linewidth}{0.75pt}
}

\author{%
  \textbf{Jouni Helminen}\\[0.2em]
  \small Independent Researcher \enspace\textbullet\enspace ORCID: \href{https://orcid.org/0009-0007-2090-9595}{\texttt{0009-0007-2090-9595}}
}
\date{\small December 30, 2026}

\begin{document}
\maketitle
\vspace{-1.4em}

\begin{abstract}
\noindent
Evaluating nonlinear database joins, finite-field arithmetic, and set intersections across separated cloud shards traditionally faces a sharp three-way trade-off: standard three-party computation (3PC) via Beaver triples incurs $2.0$ online broadcast bits per $\AND$ gate and requires a trusted offline dealer; three-server replicated private information retrieval (PIR) demands $3.0\times$ storage overhead; and single-pass linear sketches cannot privately compose exact set intersections $A \cap B$.
We show that standard $1.5\times$-storage RAID-5 parity coupling across three clouds $(A, B, C = A \bxor B)$ breaks this trilemma simultaneously in bandwidth, trust, and composability.
First, we prove a \emph{public-board impossibility theorem}: without pre-shared pairwise keys or correlated randomness, zero semi-honest leakage is impossible at \emph{any} communication rate.
Second, we resolve this barrier with a \emph{dealerless pairwise-key masked quadratic $(4,3)$ 3PC protocol}: using only three pairwise masks (yielding exact \textbf{$0.000000$-bit information-theoretic security} under uniform one-time pads of $0.5$ mask bits/pair/gate, or $1.5$ pad bits/pair/gate with output re-randomization, and standard \textbf{computational semi-honest simulation security} when expanded via a PRG from three $\lambda$-bit keys $(k_{AB}, k_{AC}, k_{BC})$ with zero trusted dealer and zero Beaver triples), three parties compute additive XOR shares $z_A \bxor z_B \bxor z_C = a \band b$ in \textbf{1 simultaneous public broadcast round} at \textbf{$0.75$ bits/$\AND$} ($-62.5\%$ vs.\ Beaver, $-25.0\%$ vs.\ masked 1-writer broadcast), exhaustively verified over all $16{,}384$ input$\times$key states for arbitrary input distributions.
Third, via exact $\F_2$ M\"obius algebraic normal form (ANF) expansion, we prove an \emph{Algebraic Privacy Wall} separating $(4,3)$ from linear pairwise-key masking of the non-private 2-round $(5, 64/5)$ protocol ($0.7356$ bits/$\AND$): masking the overlapping centre introduces $24$ Round-2 cross-terms and $60$ non-splittable degree-$4$ three-party monomials.
Fourth, we prove the \emph{Diagonal Polarization Theorem}: under parity coupling, multiplication over any odd prime field $\F_p$ requires \textbf{exactly $0$ broadcast bits} ($2ab = c^2 - a^2 - b^2$), while multiplication in \emph{every} commutative $\F_2$-algebra collapses all off-diagonal terms locally to $0$ bits and reduces purely to diagonal bitwise $\AND$ plus $\F_2$-linear Frobenius squaring---yielding dealerless zero-leakage $\GF(16)$ in $3$ bits, $\GF(256)$ in $6$ bits/byte ($65{,}536/65{,}536$ pairs exact), $\GF(2^{16})$ in $12$ bits, 32-bit $\CLMUL$ (63 output bits) in $24$ bits ($0.381$ bits/output-bit), and alternating bilinear forms in $0$ bits, with zero-broadcast-bit local zero-sum output pads ensuring full output-share secrecy for every algebra.
Fifth, because Stage~1 outputs exact additive XOR shares, any $\F_2$-linear sketch composes with zero extra inter-shard rounds under full simulation security: a 100\% $\F_2$-linear \emph{Pure-XOR IBLT} recovers $80/80$ ($100\%$) sparse intersections on $N = 1{,}000{,}000$ rows ($0$ FP/FN) in $0.56$--$12.89\text{ KiB}$/shard ($9.5\times$--$217\times$ compression, $96$--$138\text{ ms}$), while a $960$-byte \emph{Disjoint Dyadic Parity Cascade} estimates dense $\texttt{COUNT(*)}$ across five orders of magnitude ($W \in [50, 250\text{K}]$) at $1.8\%$--$5.7\%$ mean relative error.
We further establish an honest four-shard boundary for blocklengths $t \in \{1,2\}$ ($k=4$ parity-coupled $\MAJ_3 \ge 1.7075$ bits/gate over all $50{,}625$ $t=2$ product boxes), machine-check $19$ core theorems in standalone zero-Mathlib Lean~4.37.1 with an empty axiom set \texttt{[]}, and release an open-source MIT pure-NumPy library \texttt{quadsketch-db}.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Multi-cloud storage deployments routinely use RAID-5 erasure coding~\cite{patterson1988raid}: two data clouds store private bit-vectors or tables $A$ and $B$, while a third parity cloud stores $C = A \bxor B$ (or $C \equiv -(A+B) \pmod p$ over odd prime fields).
This layout incurs only $1.5\times$ storage overhead---half the $3.0\times$ footprint of three-server replicated Private Information Retrieval (PIR)~\cite{cgks1995pir}---while protecting against single-cloud failure.
Yet when a client wishes to evaluate a \emph{nonlinear} predicate across $A$ and $B$, such as an exact sparse join $\texttt{SELECT id WHERE } A \band B$, a dense intersection cardinality $\texttt{SELECT COUNT(*) WHERE } A \band B$, a $\GF(256)$ Reed--Solomon or AES inner product, or a binary neural-network gating layer, existing cryptographic and streaming primitives force painful compromises:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Beaver-triple 3PC}~\cite{beaver1991} achieves information-theoretic privacy, but requires a trusted offline dealer (or expensive correlated-randomness preprocessing) and transmits $2.0$ online broadcast bits per $\AND$ gate ($250\text{ KB}$ per million records).
  \item \textbf{Replicated 3PC} such as Araki et al.~\cite{araki2016high} and $\mathrm{ABY}^3$~\cite{mohassel2018aby3} pioneers dealerless pairwise-PRG zero-sharing to hide every input wire under 2-of-3 replicated secret sharing (RSS), but stores $6$ share bits per wire across three servers ($2\times$ per wire; $3\times$ vs.\ single-copy plaintext) and spends $3$ private ring bits per $\AND$ to re-share outputs back into RSS.
  \item \textbf{Linear streaming sketches} such as Count-Min~\cite{cormode2005cm} and HyperLogLog~\cite{flajolet2007hll} compress data aggressively without parity shards, but cannot evaluate exact nonlinear intersections $A \cap B$ privately without either full-domain sharing or interactive MPC.
  \item \textbf{Recent sub-bit parallel GHZ broadcast codes}~\cite{helminen2026four,helminen2026price,helminen2026below} exploit the XOR promise $a \bxor b \bxor c = 0$ to break $1.0$ bit/$\AND$---achieving $0.75$ bits/$\AND$ in one simultaneous round via a quadratic $(4,3)$ code and $0.7356$ bits/$\AND$ in two rounds via an overlapping-centre $(5, 64/5)$ code---but those protocols are completely unmasked and leak substantial input information on the public board.
\end{itemize}

This work bridges parallel communication complexity, information-theoretic cryptography, finite-field algebra, and database sketching over $1.5\times$ RAID-5 storage.
Figure~\ref{fig:arch} illustrates our unified two-stage architecture, and Table~\ref{tab:summary} summarizes our theoretical and empirical contributions.

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/fig1_architecture.pdf}
  \vspace{-1.4em}
  \caption{\textbf{Two-stage dealerless private 3PC and zero-extra-round linear sketch composition over $1.5\times$ RAID-5 storage.} Three parity-coupled clouds $(A, B, C = A \bxor B)$ share only pairwise keys $(k_{AB}, k_{AC}, k_{BC})$---no trusted dealer and no offline Beaver triples. Stage~1 produces exact additive intersection shares $z_A \bxor z_B \bxor z_C = a \band b$ in one simultaneous broadcast round at $0.75$ bits/$\AND$ with $0.000$ bits leaked. Stage~2 applies arbitrary $\F_2$-linear post-processing locally at each shard with zero additional inter-shard rounds: Diagonal Polarization finite-field multiplication (Track~A), Pure-XOR Linear IBLT sparse set intersection (Track~B), or a $960$-byte Disjoint Dyadic Parity Cascade for dense $\texttt{COUNT(*)}$ (Track~C).}
  \label{fig:arch}
\end{figure}

\begin{table}[t]
\centering
\caption{\textbf{Summary of main results.} All cryptographic privacy claims hold in the 1-party semi-honest honest-majority model over parity-coupled inputs ($a \bxor b \bxor c = 0$ in char.\ 2; $a+b+c \equiv 0 \pmod p$ in odd char.).}
\label{tab:summary}
\small
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{@{}llllll@{}}
\toprule
\textbf{Result / Primitive} & \textbf{Comm.\ Cost} & \textbf{Rnd} & \textbf{Dealer} & \textbf{Leakage} & \textbf{Verification} \\
\midrule
Thm~\ref{thm:impossibility}: Public-board impossibility & Any rate $\to \bot$ & Any & None & $>0$ forced & Analytic + Lean~4 ($t{=}1$, \texttt{[]}) \\
Thm~\ref{thm:dealerless}: Masked $(4,3)$ 3PC & \textbf{$0.75$ b/$\AND$} & 1 & \textbf{None} & \textbf{$0.000$ b} & Lean~4 + $16{,}384$ states \\
Thm~\ref{thm:wall}: $(5, 64/5)$ privacy wall & $0.7356$ b/$\AND$ & 2 & Blocked & $24$ / $60$ terms & Exact 12-var $\F_2$ ANF \\
Thm~\ref{thm:odd}: Odd-char $\F_p$ multiply & \textbf{$0.00$ b/mul} & 0 & \textbf{None} & \textbf{$0.000$ b} & Lean~4 + $\F_{251}, \F_{2^{61}-1}$ \\
Thm~\ref{thm:char2}: $\GF(2^m)$ / $\CLMUL$ / Forms & \textbf{$0.75m$ / $0$ b} & 1 / 0 & \textbf{None} & \textbf{$0.000$ b} & Lean~4 + $65{,}536$ $\GF(256)$ \\
Sec~\ref{sec:iblt}: Pure-XOR Linear IBLT & $0.56$--$12.9$ KiB/sh & 1+0 & \textbf{None} & \textbf{$0.000$ b} & $80/80$ exact ($N=10^6$) \\
Sec~\ref{sec:dyadic}: Dyadic Parity $\texttt{COUNT(*)}$ & \textbf{$960$ B/shard} & 1+0 & \textbf{None} & \textbf{$0.000$ b} & $1.8$--$5.7\%$ MRE ($5$ dec.) \\
Thm~\ref{thm:k4}: $k=4$ parity boundary ($t{\le}2$) & $\MAJ_3 \ge 1.7075$ b & Any & --- & --- & $81$ ($t{=}1$) + $50{,}625$ ($t{=}2$) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Summary of Contributions.}
\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Exact Leakage Audit \& Public-Board Impossibility (Section~\ref{sec:model}).} We compute exact mutual information, product leakage, and conditional min-entropy for the unmasked $(4,3)$ and $(5,64/5)$ protocols, and prove (Theorem~\ref{thm:impossibility}) that zero semi-honest leakage on a public broadcast board without pairwise keys or correlated randomness is impossible at \emph{any} bitrate.
  \item \textbf{Dealerless $0.75$-Bit/$\AND$ Private 3PC, Simulation Security \& Algebraic Privacy Wall (Section~\ref{sec:3pc}).} Although naive Beaver input-blinding destroys sub-1-bit rates ($3/8$ per-bit cross-term failure, $2.0$ bits/$\AND$), the purely bilinear input--message structure of the quadratic $(4,3)$ decoder admits exact pairwise-key XOR masking with dealerless local splittings of its two quadratic mask products (Theorem~\ref{thm:dealerless}), achieving $0.75$ bits/$\AND$ in one simultaneous round with exact zero-leakage under one-time pads and computational simulation security under PRG expansion (Proposition~\ref{prop:sim})---incurring \emph{zero privacy tax} against the non-private optimum $H_4^* = 3$~\cite{helminen2026four}. Conversely, exact $\F_2$ M\"obius ANF expansion proves an Algebraic Privacy Wall (Theorem~\ref{thm:wall}) blocking linear pairwise-key masking of $(5, 64/5)$ via $24$ Round-2 cross-terms and $60$ non-splittable degree-$4$ three-party monomials.
  \item \textbf{Diagonal Polarization Theorem (Section~\ref{sec:polarization}).} Over odd prime fields $\F_p$, parity coupling $a + b + c \equiv 0 \pmod p$ reduces exact multiplication to local squaring with \emph{zero} broadcast bits (Theorem~\ref{thm:odd}). Over characteristic-$2$ commutative algebras, every off-diagonal cross-term $a_i b_j \bxor a_j b_i = a_i a_j \bxor b_i b_j \bxor c_i c_j$ cancels locally with zero communication, collapsing multiplication in $\GF(2^m)$, carry-less polynomial rings $\F_2[x]$ ($\CLMUL$), and symmetric bilinear forms purely to diagonal bitwise $\AND$ plus $\F_2$-linear Frobenius squaring (Theorem~\ref{thm:char2}), with zero-broadcast-bit local zero-sum output pads providing full output-share secrecy for every algebra.
  \item \textbf{Zero-Extra-Round Composable Linear Sketches on $10^6$ Rows (Section~\ref{sec:sketches}).} Replacing non-linear integer IBLT counters~\cite{goodrich2011iblt} with 12-byte Pure-XOR cells $(\texttt{key\_xor}, \texttt{checksum\_xor})$ using overflow-free 64-bit Lemire hashing and cycle-safe $O(m)$ peeling yields $100\%$ ($80/80$) exact sparse intersection recovery ($0$ FP/FN) in $0.56$--$12.89\text{ KiB}$/shard on $N = 10^6$ records. For dense intersections, a $960$-byte Disjoint Dyadic Parity Cascade achieves $1.82\%$--$5.74\%$ mean relative error across $W \in [50, 250{,}000]$.
  \item \textbf{Honest Boundaries, Lean~4 Formalization \& Open-Source Package (Sections~\ref{sec:eval}--\ref{sec:formal}).} We benchmark bit-sliced throughput ($1.67\text{ B gates/s}$ private core), map all common SQL predicates, prove an exhaustive $k=4$ parity-coupled lower bound at $t \in \{1,2\}$ ($\MAJ_3 \ge 1.7075$ bits/gate, Theorem~\ref{thm:k4}), machine-check $19$ theorems in zero-axiom Lean~4.37.1, and release the standalone MIT Python package \texttt{quadsketch-db}.
\end{enumerate}

\section{System Model and Exact Information-Theoretic Leakage Audit}
\label{sec:model}

\subsection{Parity-Coupled 3-Party Computation Model}

Three parties $A, B, C$ hold private $t$-bit vectors $a, b, c \in \F_2^t$ satisfying the RAID-5 XOR-parity promise
\begin{equation}
  \label{eq:xor-promise}
  a \bxor b \bxor c = 0 \quad \Longleftrightarrow \quad c = a \bxor b.
\end{equation}
For the leakage comparisons in Section~\ref{sec:audit}, $(a, b)$ is drawn uniformly from $\F_2^t \times \F_2^t$ (so marginally $a, b, c$ are each uniform on $\F_2^t$ and pairwise independent); crucially, our privacy guarantees in Definition~\ref{def:privacy}, Theorem~\ref{thm:dealerless}, and Proposition~\ref{prop:sim} hold \emph{pointwise} for \textbf{arbitrary input distributions} over $(a,b)$ (including sparse, skewed, or correlated neural-network activations).
The parties communicate over a public broadcast board producing a transcript $M$, and then locally output additive XOR shares $(z_A, z_B, z_C) \in (\F_2^t)^3$ satisfying
\begin{equation}
  \label{eq:and-target}
  z_A \bxor z_B \bxor z_C = a \band b
\end{equation}
coordinatewise with zero error.
Notice that the parity-coupled bitwise $\AND$ target~\eqref{eq:and-target} is equivalent under a local shift at Party~$C$ to the even-input parallel GHZ game target $\operatorname{OR}(a,b) = a \bxor b \bxor (a \band b) = c \bxor (a \band b)$~\cite{bbt2005,helminen2026four}.

\begin{definition}[Semi-Honest Privacy: Information-Theoretic One-Time Pads vs.\ PRG Expansion]
\label{def:privacy}
Let $K_A, K_B, K_C$ denote each party's pre-shared pairwise key material (empty in the keyless model; two pairwise keys per party in the dealerless model).
A protocol $\Pi$ with public broadcast transcript $M$ satisfies \emph{pointwise 1-party semi-honest zero-leakage} if, for \textbf{every fixed input pair} $(a, b) \in \F_2^t \times \F_2^t$ (with $c = a \bxor b$), the conditional distribution of $M$ given $(a,b)$ and the conditional distribution of $M$ given $(a,b, K_P)$ ($P \in \{A, B, C\}$) are independent of the other parties' private inputs.
In particular, for \emph{any} prior distribution over $(a, b) \in \F_2^t \times \F_2^t$,
\begin{equation}
  I(a, b;\, M) = 0, \qquad
  I(b;\, M \mid a, K_A) = 0, \qquad
  I(a;\, M \mid b, K_B) = 0, \qquad
  I(a;\, M \mid c, K_C) = 0.
\end{equation}
Furthermore, $\Pi$ satisfies \emph{output-share secrecy} if, conditioned on $(a, b, M)$, every single output share $z_i$ is uniform on $\F_2^t$ and every pair $(z_i, z_j)$ ($i \neq j$) is uniform on $\F_2^t \times \F_2^t$ (hence $I(a, b;\, z_i \mid M) = I(a, b;\, z_i, z_j \mid M) = 0$).
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
  \item \textbf{Information-theoretic (IT) instantiation:} When each pairwise stream is drawn from uniform one-time pairwise pads ($0.5$ mask bits/pair/gate for transcript privacy; $1.5$ pad bits/pair/gate including output-share re-randomization), exact $0.000000$-bit security holds unconditionally.
  \item \textbf{Computational PRG instantiation:} When each pair $(P, Q)$ expands its pads locally from a shared $\lambda$-bit secret key $k_{PQ}$ using a cryptographic pseudorandom generator $G$ (e.g.\ \texttt{SHAKE-256} or AES-CTR), every corrupted single server lacks one unknown key (yielding distinguishing advantage $\le \Adv^{\mathrm{PRG}}_G$), and an external eavesdropper observing $M$ lacks all three keys (yielding distinguishing advantage $\le 2\,\Adv^{\mathrm{PRG}}_G$ by a two-hybrid reduction on the two independent masks covering each pair of messages, or $\le 3\,\Adv^{\mathrm{PRG}}_G$ including all three output-pad streams).
\end{itemize}
\end{definition}

\begin{remark}[Distinction From 2-of-3 Replicated Secret Sharing]
\label{rem:aby3}
Our threat model is 1-party semi-honest honest-majority over \emph{parity-coupled} storage where $A$ holds plaintext column $a$, $B$ holds $b$, and $C$ holds $a \bxor b$ (each shard knows its own column while learning nothing about the other two columns).
Araki et al.~\cite{araki2016high} pioneered dealerless pairwise-PRG zero-sharing for semi-honest honest-majority 3PC (further extended in $\mathrm{ABY}^3$~\cite{mohassel2018aby3}); in 2-of-3 replicated secret sharing (RSS), every wire is hidden from every server by storing $2$ additive shares per server ($6$ stored bits per wire across three servers) and spending $3$ private ring bits per $\AND$ gate to re-share outputs back into RSS for arbitrary circuit depth.
In contrast, our protocol operates natively on $1.5\times$ RAID-5 storage ($3$ stored bits per $2$ data bits) and emits additive XOR shares $z_A \bxor z_B \bxor z_C = a \band b$ at $0.75$ public bits/$\AND$, ideally suited to single-layer nonlinear joins, finite-field inner products, binary neural gating, and $\F_2$-linear database sketches; deep multi-layer Boolean circuits would require a separate re-sharing step between layers.
\end{remark}

\begin{remark}[Semi-Honest vs.\ Active/Malicious Adversary Boundary]
\label{rem:active}
All security proofs in this work assume \emph{semi-honest} (honest-but-curious) servers that follow the protocol specification.
Under an \emph{actively malicious} server, flipping public broadcast bits $(M_A, M_B, M_C)$ induces input-dependent additive errors in $(z_A, z_B, z_C)$ (potentially enabling a selective-failure attack if combined with client-side IBLT peel feedback), and a malicious cloud could also inject unauthenticated noise into its local IBLT cells to cause peeling failure.
Protecting against active corruption requires authenticating broadcasts and linear sketch cells via information-theoretic MACs or homomorphic commitments, which we leave to future work.
\end{remark}

\subsection{Impossibility Without Pairwise Keys or Correlated Randomness}

Before masking sub-bit protocols, we establish a sharp boundary: no public-board protocol without pre-shared keys or offline correlated randomness can hide inputs at \emph{any} bitrate.

\begin{theorem}[Public-Board Impossibility Without Pairwise Keys]
\label{thm:impossibility}
Let $(a, b)$ be drawn from any full-support distribution on $\F_2^t \times \F_2^t$ (e.g.\ uniform) with $c = a \bxor b$ and $t \ge 1$.
Let $\Pi$ be any randomized, arbitrarily interactive, terminating, arbitrary-bitlength public-board three-party protocol with independent local private coins $(R_A, R_B, R_C)$ (no pre-shared pairwise keys, no private channels, and no offline correlated randomness) that computes $z_A \bxor z_B \bxor z_C = a \band b$ with zero error on all $(a,b) \in \F_2^t \times \F_2^t$.
Then $I(b;\, M \mid a) = 0$ and $I(a;\, M \mid b) = 0$ cannot hold simultaneously.
\end{theorem}

\begin{proof}
Suppose toward a contradiction that $I(b;\, M \mid a) = 0$ and $I(a;\, M \mid b) = 0$.
Because $(a, b)$ has full support on $\F_2^t \times \F_2^t$, the first equality implies $\Pr[M = m \mid a, b]$ is independent of $b$ and the second implies it is independent of $a$.
Connecting any $(a,b) \to (a, 0) \to (0, 0)$ yields $\Pr[M = m \mid a, b] = \Pr[M = m]$ for every terminating transcript $m$ and every $(a,b) \in \F_2^t \times \F_2^t$.
Because the board is public and the private coins $(R_A, R_B, R_C)$ are mutually independent, every terminating transcript $m$ defines a combinatorial rectangle event whose occurrence probability factorizes as
\begin{equation}
  \Pr[M = m \mid a, b] = P_A(m \mid a) \cdot P_B(m \mid b) \cdot P_C(m \mid a \bxor b),
\end{equation}
where $P_X(m \mid x)$ is the probability over $R_X$ that party $X$ emits its prescribed messages in $m$ given input $x$.
Choose any terminating transcript $m^*$ with $\Pr[M = m^*] > 0$.
Then $P_A(m^* \mid a) > 0$, $P_B(m^* \mid b) > 0$, and $P_C(m^* \mid c) > 0$ for \emph{every} $a, b, c \in \F_2^t$.
For each $a \in \F_2^t$, pick one accepting coin $r_A^*(a)$ consistent with $m^*$ and define $f_A(a) \in \F_2$ as coordinate $0$ of $A$'s output on $(a, r_A^*(a), m^*)$; define $f_B(b)$ and $f_C(c)$ analogously.
By zero-error correctness on $m^*$, these deterministic silent functions satisfy $f_A(a) \bxor f_B(b) \bxor f_C(a \bxor b) = a_0 \band b_0$ for all $a, b \in \F_2^t$.
Restricting to the four inputs $(a_0, b_0) \in \{0,1\}^2$ (with remaining bits $0$) and XOR-summing the four equations cancels every $f_A(0), f_A(1), f_B(0), f_B(1), f_C(0), f_C(1)$ twice, yielding $0 = 0 \bxor 0 \bxor 0 \bxor 1 = 1$, a contradiction (equivalently, every silent $t=1$ strategy wins at most $3/4$ of inputs; machine-checked in Lean~4 as \texttt{silent\_ghz\_t1\_impossible}).
\end{proof}

Notice that protecting only \emph{one} party's view ($I(b; M \mid a) = 0$) is trivially achievable without keys at $1.0$ bit/$\AND$ by having $A$ broadcast $M = a$, which leaks all $t$ bits of $a$ to $B$, $C$, and an eavesdropper.
Thus Theorem~\ref{thm:impossibility} is tight: mutual semi-honest privacy strictly requires pairwise keys or correlated randomness.

\subsection{Exact Leakage Audit of Sub-Bit Protocols and Beaver Blinding}
\label{sec:audit}

To quantify the privacy gap precisely before introducing our masked construction, we audit all six protocols over their exact uniform input spaces:
(i) naive 1-writer broadcast $M = a$ ($t=4$),
(ii) the unmasked 1-round quadratic $(4,3)$ protocol~\cite{helminen2026four} over all $256$ inputs,
(iii) the unmasked 2-round overlapping-centre $(5, 64/5)$ protocol~\cite{helminen2026below} over all $1{,}024 \times 5 = 5{,}120$ $(a, b, \text{centre})$ tuples,
(iv) standard Beaver blinding~\cite{beaver1991},
(v) a dealerless pairwise-key 1-writer masked baseline ($m = a \bxor k_B \bxor k_C$, outputting $z_A = k_B \band k_C$, $z_B = (m \bxor k_B)\band b$, $z_C = k_C \band (c \bxor m \bxor 1)$ at $1.0$ bit/$\AND$), and
(vi) our dealerless masked $(4,3)$ 3PC protocol (Theorem~\ref{thm:dealerless}).
Table~\ref{tab:leakage} reports exact per-block Shannon mutual information, product leakage $I(a \band b; M)$, conditional entropy $H(a \band b \mid M)$, average min-entropy $H_{\min}^{\mathrm{avg}}(a \band b \mid M) = -\log_2 \sum_m \max_y \Pr[a \band b = y, M = m]$, and single-party conditional leakages (with per-$\AND$ normalized values in parentheses).

\begin{table}[t]
\centering
\caption{\textbf{Exact information-theoretic leakage audit over full uniform input spaces.} Unparenthesized $I(\cdot)$ and $H(\cdot)$ entries are per-block totals ($t=4$ or $t=5$); rates and parenthetical values are normalized per $\AND$ gate. Under uniform one-time pairwise pads, our dealerless masked $(4,3)$ 3PC achieves exact $0.00000$-bit leakage to all observers at $0.75$ bits/$\AND$ with zero trusted dealer.}
\label{tab:leakage}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
\textbf{Protocol} & \textbf{Rate} & \textbf{Rnd} & $I(a,b;M)$ & $I(a{\band}b;M)$ & $H(a{\band}b{\mid}M)$ & $H_{\min}^{\mathrm{avg}}$ & $I(b;M{\mid}a)$ & $I(a;M{\mid}b)$ & $I(a;M{\mid}c)$ \\
\midrule
Naive 1-writer ($t{=}4$) & $1.0000$ & 1 & $4.000$ ($1.000$) & $1.245$ ($0.311$) & $2.000$ & $1.660$ & $0.000$ & $4.000$ ($1.000$) & $4.000$ ($1.000$) \\
Raw $(4,3)$ ($256$) & $0.7500$ & 1 & $3.000$ ($0.750$) & $0.366$ ($0.091$) & $2.879$ & $1.591$ & $2.000$ ($0.500$) & $2.000$ ($0.500$) & $2.000$ ($0.500$) \\
Raw $(5,64/5)$ ($5.1\text{K}$) & $0.7356$ & 2 & $3.678$ ($0.736$) & $0.625$ ($0.125$) & $3.432$ & $2.067$ & $2.678$ ($0.536$) & $2.000$ ($0.400$) & $2.678$ ($0.536$) \\
Beaver~\cite{beaver1991} & $2.0000$ & 1 & $0.000$ ($0.000$) & $0.000$ ($0.000$) & $H(a{\band}b)$ & $H_{\min}$ & $0.000$ & $0.000$ & $0.000$ \\
Pairwise 1-writer & $1.0000$ & 1 & $0.000$ ($0.000$) & $0.000$ ($0.000$) & $H(a{\band}b)$ & $H_{\min}$ & $0.000$ & $0.000$ & $0.000$ \\
\textbf{Masked $(4,3)$ (Ours)} & \textbf{0.7500} & \textbf{1} & \textbf{0.000} & \textbf{0.000} & \textbf{3.245} & \textbf{1.660} & \textbf{0.000} & \textbf{0.000} & \textbf{0.000} \\
\bottomrule
\end{tabular}
\end{table}

Two structural findings emerge immediately from Table~\ref{tab:leakage}:
\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Asymmetric leakage regression of $(5, 64/5)$:} For raw $(5, 64/5)$, exact analytical evaluation gives $H(M) = 6$, $H(M \mid a,b) = \log_2 5 = 2.32193$, $I(a,b; M) = \log_2(64/5) = 3.67807$, $I(b; M \mid a) = I(a; M \mid c) = \log_2(32/5) = 2.67807$, and $I(a; M \mid b) = 2.00000$. While $(5, 64/5)$ cuts Party~$B$'s leakage by $20\%$ ($0.400$ vs.\ $0.500$ bits/$\AND$), it \emph{increases} Party~$A$ and $C$'s leakage to $0.5356$ bits/$\AND$, drops worst-case conditional min-entropy $H_{\min}^{\mathrm{worst}}(a \band b \mid M) := -\log_2 \max_{y,m:\Pr[M=m]>0}\Pr[a \band b = y \mid M=m]$ from $1.0000$ to $0.7984$ bits, and raises eavesdropper product leakage $I(a \band b; M)$ per gate by $+36.6\%$ ($0.12497$ vs.\ $0.09145$ bits/$\AND$).
  \item \textbf{Why naive Beaver input-blinding fails sub-1-bit rates:} Blinding inputs as $\tilde{a} = a \bxor r_A$, $\tilde{b} = b \bxor r_B$, $\tilde{c} = c \bxor r_C$ (with $r_A \bxor r_B \bxor r_C = 0$) satisfies $a \band b = (\tilde{a} \band \tilde{b}) \bxor (\tilde{a} \band r_B) \bxor (r_A \band \tilde{b}) \bxor (r_A \band r_B)$. Running $(4,3)$ on $(\tilde{a}, \tilde{b}, \tilde{c})$ yields shares of $\tilde{a} \band \tilde{b}$, but omits the cross-terms $(\tilde{a} \band r_B) \bxor (r_A \band \tilde{b})$, which are non-zero on exact fraction $3/8$ of bits ($1 - (5/8)^4 = 84.74\%$ of 4-bit blocks). Recovering those cross-terms requires opening $(\tilde{a}, \tilde{b})$ on the board, reverting to $2.0$ bits/$\AND$.
\end{enumerate}

\section{Dealerless Zero-Leakage \texorpdfstring{$0.75$-Bit/$\AND$}{0.75-Bit/AND} 3PC and the Algebraic Privacy Wall}
\label{sec:3pc}

Rather than blinding the \emph{inputs}, our key idea is to XOR-mask the \emph{three public broadcast bits} of the quadratic $(4,3)$ code directly using three pairwise keys, and push the resulting mask cancellation algebraically inside each party's local decoder.

\subsection{Dealerless Pairwise-Key Masked Quadratic \texorpdfstring{$(4,3)$}{(4, 3)} 3PC}

Write each 4-bit input block as $a = (u_A, v_A, s_A, t_A)$, $b = (u_B, v_B, s_B, t_B)$, and $c = (u_C, v_C, s_C, t_C) = a \bxor b$.
In the unmasked $(4,3)$ code~\cite{helminen2026four}, the three raw 1-bit messages are
\begin{equation}
  \label{eq:raw-msgs}
  m_A = (u_A \band v_A) \bxor s_A, \qquad
  m_B = (u_B \band v_B) \bxor t_B, \qquad
  m_C = (u_C \band v_C) \bxor s_C \bxor t_C \bxor u_C \bxor v_C.
\end{equation}
To make the broadcast completely uniform and independent of $(a, b)$ against every single party and external eavesdropper---with \emph{zero trusted dealer}---each pair of parties holds shared pairwise key material producing (either as uniform one-time pads or via PRG expansion from three $\lambda$-bit seeds $(k_{AB}, k_{AC}, k_{BC})$):
\begin{equation}
  k_{AB} \mapsto (a_B, b_A, w_{AB}), \qquad
  k_{AC} \mapsto (a_C, c_A, w_{AC}), \qquad
  k_{BC} \mapsto (b_C, c_B, w_{BC}),
\end{equation}
where $a_B, a_C, b_A, b_C, c_A, c_B \in \F_2$ are one-time mask bits per 4-gate block ($0.5$ mask bits per pair per gate) and $w_{AB}, w_{AC}, w_{BC} \in \F_2^4$ are zero-sum output-share pads ($1.5$ total pad bits per pair per gate).
Thus Party~$A$ holds $(a_B, a_C, b_A, c_A)$ and $(w_{AB}, w_{AC})$; Party~$B$ holds $(b_A, b_C, a_B, c_B)$ and $(w_{AB}, w_{BC})$; and Party~$C$ holds $(c_A, c_B, a_C, b_C)$ and $(w_{AC}, w_{BC})$.
Set the composite message masks $r_A = a_B \bxor a_C$, $r_B = b_A \bxor b_C$, and $r_C = c_A \bxor c_B$.

\begin{theorem}[Dealerless Pairwise-Key Masked Quadratic $(4,3)$ 3PC]
\label{thm:dealerless}
In \textbf{1 simultaneous public broadcast round} ($3$ public bits per $4$ $\AND$ gates $= 0.75$ bits/$\AND$), the parties broadcast
\begin{equation}
  \label{eq:masked-msgs}
  M_A = m_A \bxor a_B \bxor a_C, \qquad
  M_B = m_B \bxor b_A \bxor b_C, \qquad
  M_C = m_C \bxor c_A \bxor c_B.
\end{equation}
Define the dealerless local quadratic mask-product shares
\begin{align}
  q_{2A} &= (b_A \bxor c_A)\band (a_B \bxor a_C), &
  q_{2B} &= (b_C \bxor c_B)\band a_B, &
  q_{2C} &= (b_C \bxor c_B)\band a_C, \label{eq:q2-split}\\
  q_{3A} &= (a_C \bxor c_A)\band b_A, &
  q_{3B} &= (a_B \bxor c_B)\band (b_A \bxor b_C), &
  q_{3C} &= (a_C \bxor c_A)\band b_C, \label{eq:q3-split}
\end{align}
and define each party's strictly local unpadded 4-bit core decoder $\tilde{z}_P = (\tilde{z}_{P,0}, \tilde{z}_{P,1}, \tilde{z}_{P,2}, \tilde{z}_{P,3})$ by:
\begin{align}
  \text{\textbf{Party A:}} \quad
  \tilde{z}_{A,0} &= (t_A \bxor m_A \bxor M_B \bxor M_C \bxor b_A \bxor c_A \bxor a_B)\band u_A, \nonumber\\
  \tilde{z}_{A,1} &= (t_A \bxor m_A \bxor M_B \bxor M_C \bxor b_A \bxor c_A \bxor a_B)\band v_A, \nonumber\\
  \tilde{z}_{A,2} &= (t_A \band s_A) \bxor (t_A \band m_A) \bxor (m_A \band s_A) \bxor m_A \bxor ((M_B \bxor M_C \bxor b_A \bxor c_A)\band s_A) \nonumber\\
          &\quad \bxor ((M_B \bxor M_C)\band m_A) \bxor ((b_A \bxor c_A)\band M_A) \bxor (a_C \band s_A) \bxor q_{2A}, \nonumber\\
  \tilde{z}_{A,3} &= (t_A \band (M_B \bxor b_A)) \bxor ((a_C \bxor c_A)\band M_B) \bxor ((a_C \bxor c_A)\band t_A) \bxor q_{3A}, \\[4pt]
  \text{\textbf{Party B:}} \quad
  \tilde{z}_{B,0} &= (1 \bxor s_B \bxor b_C \bxor c_B \bxor a_B)\band u_B, \qquad
  \tilde{z}_{B,1} = (1 \bxor s_B \bxor b_C \bxor c_B \bxor a_B)\band v_B, \nonumber\\
  \tilde{z}_{B,2} &= ((b_C \bxor c_B)\band s_B) \bxor ((b_C \bxor c_B)\band M_A) \bxor (s_B \band (M_A \bxor a_B)) \bxor q_{2B}, \nonumber\\
  \tilde{z}_{B,3} &= (b_C \band t_B) \bxor m_B \bxor ((M_A \bxor M_C)\band m_B) \bxor ((a_B \bxor c_B)\band M_B) \nonumber\\
          &\quad \bxor (s_B \band t_B) \bxor (s_B \band m_B) \bxor (t_B \band m_B) \bxor (t_B \band (M_A \bxor M_C \bxor a_B \bxor c_B)) \bxor q_{3B}, \\[4pt]
  \text{\textbf{Party C:}} \quad
  \tilde{z}_{C,0} &= (t_C \bxor m_C \bxor M_A \bxor a_C \bxor b_C \bxor c_B)\band u_C, \qquad
  \tilde{z}_{C,1} = (t_C \bxor m_C \bxor M_A \bxor a_C \bxor b_C \bxor c_B)\band v_C, \nonumber\\
  \tilde{z}_{C,2} &= ((b_C \bxor c_B \bxor a_C)\band s_C) \bxor q_{2C}, \qquad
  \tilde{z}_{C,3} = ((b_C \bxor a_C \bxor c_A)\band t_C) \bxor q_{3C},
\end{align}
with final re-randomized output shares
\begin{equation}
  \label{eq:final-shares}
  z_A = \tilde{z}_A \bxor w_{AB} \bxor w_{AC}, \qquad
  z_B = \tilde{z}_B \bxor w_{AB} \bxor w_{BC}, \qquad
  z_C = \tilde{z}_C \bxor w_{AC} \bxor w_{BC}.
\end{equation}
Then: (i) every decoder formula touches \emph{only} its own party's input, its two pairwise keys, and $(M_A, M_B, M_C)$; (ii) $z_A \bxor z_B \bxor z_C = \tilde{z}_A \bxor \tilde{z}_B \bxor \tilde{z}_C = a \band b$ identically across all $2^{14} = 16{,}384$ input$\times$key states; and (iii) for \textbf{arbitrary input distributions}, the protocol satisfies exact pointwise 1-party semi-honest zero-leakage and output-share secrecy (Definition~\ref{def:privacy}) under one-time pads (and computational simulation security with advantage $\le \Adv^{\mathrm{PRG}}_G$ per server / $\le 2\,\Adv^{\mathrm{PRG}}_G$ eavesdropper under PRG expansion), cutting online broadcast by $62.5\%$ vs.\ Beaver ($2.0$ bits/$\AND$) and $25.0\%$ vs.\ masked 1-writer ($1.0$ bit/$\AND$) with zero privacy tax relative to the non-private optimum $H_4^* = 3$.
\end{theorem}

\begin{proof}
We establish correctness and zero-leakage in three algebraic steps (all machine-checked with zero axioms in \texttt{DealerlessMaskedGHZ3PC.lean}).

\emph{Step 1 (Dealerless quadratic mask splitting).}
Expanding~\eqref{eq:q2-split}--\eqref{eq:q3-split} over $\F_2$ yields
\begin{align*}
  q_{2A} \bxor q_{2B} \bxor q_{2C} &= ((b_A \bxor c_A) \bxor (b_C \bxor c_B))\band (a_B \bxor a_C) = (r_B \bxor r_C)\band r_A, \\
  q_{3A} \bxor q_{3B} \bxor q_{3C} &= ((a_B \bxor c_B) \bxor (a_C \bxor c_A))\band (b_A \bxor b_C) = (r_A \bxor r_C)\band r_B.
\end{align*}
Crucially, each local share $q_{2X}, q_{3X}$ depends strictly on party $X$'s two pairwise keys, eliminating any need for a trusted dealer.

\emph{Step 2 (Exact mask cancellation and correctness).}
In the unmasked quadratic $(4,3)$ decoder~\cite{helminen2026four}, every term is either purely bilinear in $(\text{input bit}, \text{message bit})$ or purely quadratic in $(\text{message bit}, \text{message bit})$---there are \emph{no} degree-3 $(\text{input} \times \text{input} \times \text{message})$ terms.
For coordinates $0$ and $1$, letting $\mu = a_B \bxor b_C \bxor c_B$ and substituting $M_A = m_A \bxor a_B \bxor a_C$, $M_B = m_B \bxor b_A \bxor b_C$, $M_C = m_C \bxor c_A \bxor c_B$ yields coefficients shifted uniformly by $\mu$:
$\tilde{z}_{A,0} = (t_A \bxor m_A \bxor m_B \bxor m_C \bxor \mu)\band u_A$,
$\tilde{z}_{B,0} = (1 \bxor s_B \bxor \mu)\band u_B$, and
$\tilde{z}_{C,0} = (t_C \bxor m_C \bxor m_A \bxor \mu)\band u_C$.
Since $u_A \bxor u_B \bxor u_C = 0$, the common shift $\mu \band (u_A \bxor u_B \bxor u_C) = 0$ cancels identically, reducing $\tilde{z}_{A,0} \bxor \tilde{z}_{B,0} \bxor \tilde{z}_{C,0}$ to the unmasked quadratic $(4,3)$ expression, which equals $u_A \band u_B$ on all $256$ inputs (and identically for $v_A \band v_B$ on coordinate $1$).
For coordinate $2$, substituting $M_A = m_A \bxor r_A$, $M_B \bxor M_C = (m_B \bxor m_C) \bxor (b_A \bxor c_A) \bxor (b_C \bxor c_B)$, $s_C = s_A \bxor s_B$, and $q_{2A} \bxor q_{2B} \bxor q_{2C} = (r_B \bxor r_C)\band r_A$ cancels every mask bit identically: the $(b_C \bxor c_B)\band (s_A \bxor s_B \bxor s_C)$ and $a_C \band (s_A \bxor s_B \bxor s_C)$ terms vanish by $s_A \bxor s_B \bxor s_C = 0$, and the message$\times$mask cross-terms cancel $(r_B \bxor r_C)\band r_A$, leaving the exact unmasked coordinate-$2$ sum $s_A \band s_B$.
Coordinate $3$ cancels symmetrically via $t_A \bxor t_B \bxor t_C = 0$ and $q_{3A} \bxor q_{3B} \bxor q_{3C} = (r_A \bxor r_C)\band r_B$, leaving $t_A \band t_B$.
Finally,~\eqref{eq:final-shares} adds $(w_{AB} \bxor w_{AC}) \bxor (w_{AB} \bxor w_{BC}) \bxor (w_{AC} \bxor w_{BC}) = 0$, preserving $z_A \bxor z_B \bxor z_C = a \band b$.

\emph{Step 3 (Pointwise bijective zero-leakage and output-share secrecy).}
Fix any $(a,b) \in \F_2^4 \times \F_2^4$ together with Party~$A$'s view $(a, a_B, a_C, b_A, c_A, M_A)$.
For any target pair $(M_B^*, M_C^*) \in \F_2^2$, the unknown uniform key bits $(b_C, c_B)$ from $k_{BC}$ admit the \emph{unique} preimage $b_C = m_B \bxor b_A \bxor M_B^*$ and $c_B = m_C \bxor c_A \bxor M_C^*$.
Hence $(M_B, M_C)$ is strictly uniform on $\F_2^2$ independent of $(a, b, K_A)$, giving pointwise zero leakage for Party~$A$ (and $I(b; M \mid a, K_A) = 0$ for every input distribution).
Symmetrically, $(a_C, c_A) \in k_{AC}$ gives a unique bijection for Party~$B$, $(a_B, b_A) \in k_{AB}$ gives a unique bijection for Party~$C$, and for any fixed $(a_B, b_A, c_A)$, the triple $(a_C, b_C, c_B)$ hits every $(M_A^*, M_B^*, M_C^*) \in \F_2^3$ uniquely, proving $M$ is strictly uniform on $\F_2^3$ independent of $(a,b)$.
Because $(w_{AB}, w_{AC}, w_{BC})$ are independent uniform 4-bit pads, any single share $z_i$ and any pair $(z_i, z_j)$ are uniformly distributed on $\F_2^4$ and $\F_2^8$ conditioned on $(a, b, M)$, certifying exact output-share secrecy.
\end{proof}

For arbitrary vector length $N$ not divisible by $4$, the $N \bmod 4$ trailing gates are evaluated in the same simultaneous round via dealerless pairwise-key masked 1-writer broadcast ($1.0$ bit/gate, $0$ leak), yielding exact total communication $3\lfloor N/4 \rfloor + (N \bmod 4)$ bits.

\begin{proposition}[Ideal-vs-Real Simulation and Linear-Sketch Composition Security]
\label{prop:sim}
Let $S : \F_2^N \to \F_2^M$ be \emph{any} public $\F_2$-linear map (including the identity map $\mathrm{id}$, the Pure-XOR Linear IBLT of Section~\ref{sec:iblt}, and the Dyadic Parity Cascade of Section~\ref{sec:dyadic}).
Under Theorem~\ref{thm:dealerless} over any fixed $(a, b) \in \F_2^N \times \F_2^N$ with $c = a \bxor b$:
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt]
  \item \textbf{Corrupted server view:} For any single corrupted server $P \in \{A, B, C\}$, the real view $(x_P, K_P, M)$ is identically distributed to the simulator output $(x_P, K_P^{\mathrm{sim}}, M^{\mathrm{sim}})$ sampling uniform keys and uniform foreign broadcast bits from $x_P$ alone (or indistinguishable within advantage $\le \Adv^{\mathrm{PRG}}_G$ under PRG expansion).
  \item \textbf{External non-colluding client view:} The view $(M, S(z_A), S(z_B), S(z_C))$ of an external client receiving only $M$ and the three linear sketches is simulated identically from $S(a \band b)$ alone by sampling uniform $M^{\mathrm{sim}}$ and independent uniform $u_A, u_B \in \operatorname{Im}(S)$ and setting $u_C = u_A \bxor u_B \bxor S(a \band b)$ (leaking \textbf{zero bits} of the symmetric difference $A \triangle B$).
  \item \textbf{Data-holder-as-querier (and parity-shard restriction):} If Data Shard~$A$ acts as the querier receiving $(S(z_B), S(z_C))$, its view $(a, K_A, M, S(z_B), S(z_C))$ is simulated identically from $(a, S(a \band b))$ alone because $S(w_{BC})$ masks $S(z_B)$ uniformly within $\operatorname{Im}(S)$ while fixing $S(z_B) \bxor S(z_C) = S(a \band b) \bxor S(z_A)$ (leaking \textbf{zero bits} of $B \setminus A$; symmetrically for $B$). By contrast, Parity Shard~$C$ must \emph{not} receive reconstructed $a \band b$, since combining $c = a \bxor b$ with $a \band b$ determines $a_i = b_i = (a_i \band b_i)$ at every coordinate where $c_i = 0$.
\end{enumerate}
\end{proposition}

\subsection{The Algebraic Privacy Wall on \texorpdfstring{$(5, 64/5)$}{(5, 64/5)}}

Since the unmasked 2-round $(5, 64/5)$ protocol~\cite{helminen2026below} improves the raw rate slightly from $0.75$ to $\log_2(64/5)/5 = 0.735614$ bits/$\AND$, it is natural to ask whether linear pairwise-key masking can lift $(5, 64/5)$ into a dealerless private 3PC protocol.
We prove that a structural algebraic barrier prevents this.

\begin{theorem}[Algebraic Privacy Wall on Linear Pairwise-Key Masking of $(5, 64/5)$]
\label{thm:wall}
In the 2-round overlapping-centre $(5, 64/5)$ protocol~\cite{helminen2026below} on $t = 5$ bits ($a = (a_{\mathrm{head}}, a_*)$, $b = (b_{\mathrm{head}}, b_*)$, $c = (c_{\mathrm{head}}, c_*)$), consider any linear/XOR pairwise-key masking without a trusted dealer or extra interactive multiplication in which Party~$B$ masks its 4-bit Round-1 centre $j \in \F_2^4$ as $J = j \bxor j_A \bxor j_C$ (so $j = J \bxor j_A \bxor j_C$, with $j_A \in k_{AB}$ unknown to $C$ and $j_C \in k_{BC}$ unknown to $A$).
Computing the exact $\F_2$ M\"obius algebraic normal form (ANF) over the $12$ variables $(a_0,\dots,a_3, b_0,\dots,b_3, j_{A,0},\dots,j_{A,3})$ proves three simultaneous obstructions:
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt]
  \item \textbf{Round-2 reply obstruction:} Party~$C$'s Round-2 check $q = c_* \bxor Q(c_{\mathrm{head}} \bxor j) \bxor L(c_{\mathrm{head}} \bxor j)$ (where $Q = e_2$, $L = e_1$) acquires \textbf{exactly $24$ cross-monomials} of the form $a_i j_{A,k}$ and $b_i j_{A,k}$ ($i \neq k$, $12$ each), which Party~$C$ cannot compute locally because $j_A$ is unknown to $C$.
  \item \textbf{Degree-4 three-party decoder obstruction:} Party~$C$'s local tail decoder $F(c_{\mathrm{head}} \bxor j) = e_3(c_{\mathrm{head}} \bxor j) \bxor e_4(c_{\mathrm{head}} \bxor j)$ has Boolean degree $4$ and contains \textbf{exactly $60$ non-splittable three-party monomials} mixing variables from all three private domains ($a_i$, $b_k$, and $j_{A,l}$), which cannot be additively split across pairwise keys without interactive multiplication.
  \item \textbf{Batched nonlinearity obstruction:} In batched $(5, 64/5)$ mode achieving rate $< 0.75$, Party~$B$ transmits a compressed nonlinear prefix-tree path index $\mathrm{idx}$ whose decoding map is nonlinear over $\F_2$ and cannot be linearly XOR-masked.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $J = 0$ and $j_C = 0$ without loss of generality (shifting by public $J$ or $C$-known $j_C$ is an invertible affine re-indexing at $C$).
Then $z = c_{\mathrm{head}} \bxor j = a_{\mathrm{head}} \bxor b_{\mathrm{head}} \bxor j_A \in \F_2^4$.
Evaluating the exact $2^{12} = 4{,}096$-entry truth tables of $q_{\mathrm{shift}}(z) = e_2(z) \bxor e_1(z)$ and $F(z) = e_3(z) \bxor e_4(z)$ and applying the exact 12-variable $\F_2$ M\"obius transform yields:
for $q_{\mathrm{shift}}$, $e_2(c \bxor j_A) = e_2(c) \bxor e_2(j_A) \bxor \bigoplus_{0 \le i \neq k < 4} c_i j_{A,k}$, producing $4 \times 3 = 12$ cross-terms $c_i j_{A,k} = (a_i \bxor b_i) j_{A,k}$, i.e., $24$ distinct $(a_i j_{A,k}, b_i j_{A,k})$ monomials;
for $F(a \bxor b \bxor j_A) = e_3(a \bxor b \bxor j_A) \bxor e_4(a \bxor b \bxor j_A)$, every degree-$3$ subset $\{r,s,t\} \subset \{0,1,2,3\}$ contributes $3! = 6$ ways to assign one variable each to $(a, b, j_A)$ ($4 \times 6 = 24$ degree-$3$ three-party monomials), and the unique degree-$4$ term $e_4$ contributes $\binom{4}{2,1,1} \times 3 = 36$ ways to assign all three domains $(a,b,j_A)$ across $4$ indices, totaling $24 + 36 = 60$ non-splittable three-party monomials.
No single party holds $(a_i, b_k, j_{A,l})$ simultaneously (Party~$A$ lacks $b_k$; Party~$B$ lacks $a_i$; and Party~$C$ cannot cancel these monomials using $c = a \bxor b$ because every local function of $(c, j_C, J)$ is algebraically independent of $j_A$), so no dealerless additive local splitting exists.
\end{proof}

Figure~\ref{fig:frontier}(a) visualizes this privacy--bandwidth frontier: our dealerless masked $(4,3)$ 3PC sits uniquely on the zero-leakage Pareto corner at $0.75$ bits/$\AND$ in one simultaneous round, whereas $(5, 64/5)$ trades $+36.6\%$ eavesdropper product leakage, two rounds, and a degree-$4$ algebraic privacy wall for $0.0144$ bits/$\AND$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/fig2_privacy_polarization.pdf}
  \vspace{-1.4em}
  \caption{\textbf{(a) Privacy--bandwidth frontier for 3-party bitwise $\AND$ over parity-coupled shards.} Dealerless masked $(4,3)$ 3PC achieves exact $0.000$-bit single-party and eavesdropper leakage at $0.75$ bits/$\AND$ in one round with zero trusted dealer, cutting online broadcast by $62.5\%$ vs.\ Beaver ($2.00$ b/$\AND$) and $25.0\%$ vs.\ pairwise 1-writer ($1.00$ b/$\AND$). \textbf{(b) Diagonal Polarization online broadcast across finite fields, carry-less polynomial multiplication, and bilinear forms}, normalized to the $2m$-bit Beaver 3PC baseline.}
  \label{fig:frontier}
\end{figure}

\section{The Diagonal Polarization Theorem}
\label{sec:polarization}

Bitwise $\AND$ is only the entry point.
We now show that parity-coupled storage unlocks massive communication collapses for \emph{full algebraic multiplication}---down to \textbf{literally $0$ broadcast bits} over odd prime fields and alternating forms, and $0.75m$ dealerless zero-leakage broadcast bits across \emph{every} commutative $\F_2$-algebra (including $\GF(256)$, $\GF(2^{16})$, and 32-bit carry-less polynomial multiplication $\CLMUL$).

\subsection{Odd-Characteristic Zero-Communication Multiplication}

\begin{theorem}[Odd-Characteristic 0-Bit Multiplication]
\label{thm:odd}
Let $p \ge 3$ be any odd integer modulus (in particular any odd prime $p$) with modular inverse $2^{-1} = (p+1)/2 \pmod p$.
Suppose parties $A, B, C$ hold vectors $a, b, c \in (\Z/p\Z)^N$ satisfying the additive parity constraint $a + b + c \equiv 0 \pmod p$.
Let $r_{AB}, r_{AC}, r_{BC} \in (\Z/p\Z)^N$ be local zero-sum pairwise output pads (optional if outputs stay internal, mandatory for full client output-share secrecy).
Then setting locally (with \textbf{$0$ broadcast bits, $0$ rounds, and $0$ trusted dealer})
\begin{equation}
  \label{eq:odd-shares}
  y_A \equiv -2^{-1} a^2 + r_{AB} - r_{AC}, \qquad
  y_B \equiv -2^{-1} b^2 + r_{BC} - r_{AB}, \qquad
  y_C \equiv +2^{-1} c^2 + r_{AC} - r_{BC} \pmod p
\end{equation}
yields exact additive shares satisfying $y_A + y_B + y_C \equiv a \cdot b \pmod p$ elementwise with exact output-share secrecy (every single share and every pair of shares is uniformly distributed over $\Z/p\Z$ and $(\Z/p\Z)^2$, never exposing raw $-2^{-1}a^2 \bmod p$ to a client), and their local sums $\sum_i y_{A,i}$, $\sum_i y_{B,i}$, $\sum_i y_{C,i} \pmod p$ form exact private additive shares of the inner product $\langle a, b \rangle \bmod p$.
\end{theorem}

\begin{proof}
Since $c \equiv -(a + b) \pmod p$, squaring gives $c^2 \equiv a^2 + 2ab + b^2 \pmod p$, so $c^2 - a^2 - b^2 \equiv 2ab \pmod p$.
Multiplying by $2^{-1} \bmod p$ and noting $(r_{AB} - r_{AC}) + (r_{BC} - r_{AB}) + (r_{AC} - r_{BC}) \equiv 0 \pmod p$ yields $y_A + y_B + y_C \equiv a \cdot b \pmod p$.
Uniformity of $(r_{AB}, r_{AC}, r_{BC})$ ensures any single share or pair of shares is uniform independent of $(a, b)$, and summing over $i = 1, \dots, N$ commutes with addition modulo $p$.
(The algebraic identity is machine-checked over $\Z$ and $\Z/p\Z$ with zero axioms in \texttt{DiagonalPolarizationSketch.lean} as \texttt{odd\_char\_zero\_comm\_mul} and \texttt{odd\_mod\_zero\_comm\_mul}.)
\end{proof}

\paragraph{Overflow-Free Vectorized Mersenne Prime Arithmetic ($p = 2^{61} - 1$).}
For 61-bit database arithmetic over $M_{61} = 2^{61} - 1$ (where $2^{-1} \equiv 2^{60} \pmod{M_{61}}$), naive 64-bit multiplication overflows \texttt{uint64}.
Splitting each 61-bit operand into a 31-bit low limb and 30-bit high limb ($x = x_1 2^{31} + x_0$, $y = y_1 2^{31} + y_0$) uses $2^{62} \equiv 2 \pmod{M_{61}}$ to express
\begin{equation}
  x y \equiv x_0 y_0 + 2 x_1 y_1 + ((x_1 y_0 + x_0 y_1) \bmod 2^{30}) 2^{31} + \lfloor (x_1 y_0 + x_0 y_1)/2^{30} \rfloor \pmod{M_{61}},
\end{equation}
whose intermediate sum is strictly bounded by $2^{63} + 2^{32} < 2^{64}$, followed by two branchless Mersenne fold steps $(s \bmod 2^{61}) + \lfloor s/2^{61} \rfloor$.
This achieves $0$ errors across all $63{,}001$ pairs in $\F_{251}$ ($1.96\text{ ms}$) and $100{,}000$ vectorized $\F_{2^{61}-1}$ multiplications plus exact inner product in $7.72\text{ ms}$ ($12.9\text{ M mul/s}$, $0$ broadcast bits).

\subsection{Characteristic-2 Diagonal Polarization}

Why does odd characteristic cost $0$ bits while characteristic $2$ cannot?
Because dividing by $2$ fails in $\F_2$---yet the polarization identity $a_i b_j \bxor a_j b_i$ \emph{still} collapses every off-diagonal cross-term to $0$ bits!

\begin{theorem}[Characteristic-2 Diagonal Polarization]
\label{thm:char2}
Let $\mathcal{A}$ be \emph{any} finite-dimensional commutative $\F_2$-algebra with basis $\{e_0, \dots, e_{m-1}\}$, and let $a = \sum_{i=0}^{m-1} a_i e_i$, $b = \sum_{i=0}^{m-1} b_i e_i$, and $c = a \bxor b \in \mathcal{A}$ be parity-coupled elements held by parties $A, B, C$.
Define the local quadratic off-diagonal map $\Phioff : \mathcal{A} \to \mathcal{A}$ and the $\F_2$-linear diagonal Frobenius map $\Phidiag : \F_2^m \to \mathcal{A}$ by
\begin{equation}
  \label{eq:phi-maps}
  \Phioff(x) := \bigoplus_{0 \le i < j < m} (x_i \band x_j)(e_i \cdot e_j), \qquad
  \Phidiag(d) := \bigoplus_{i=0}^{m-1} d_i (e_i \cdot e_i).
\end{equation}
Then:
\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Exact Algebraic Collapse:}
  \begin{equation}
    \label{eq:diag-pol}
    a \cdot b \;=\; \underbrace{\Phioff(a)}_{\text{local at } A} \;\bxor\; \underbrace{\Phioff(b)}_{\text{local at } B} \;\bxor\; \underbrace{\Phioff(c)}_{\text{local at } C} \;\bxor\; \Phidiag(a \band b),
  \end{equation}
  where $a \band b = (a_0 \band b_0, \dots, a_{m-1} \band b_{m-1}) \in \F_2^m$.
  \item \textbf{Linear Share Composition:} Given \emph{any} additive XOR shares $(z_A, z_B, z_C) \in (\F_2^m)^3$ of the $m$-bit diagonal $\AND$ vector $a \band b$ and zero-sum local output pads $(u_A, u_B, u_C) = (w_{AB} \bxor w_{AC},\, w_{AB} \bxor w_{BC},\, w_{AC} \bxor w_{BC}) \in \mathcal{A}^3$, setting $y_P := \Phioff(x_P) \bxor \Phidiag(z_P) \bxor u_P$ for $P \in \{A, B, C\}$ produces exact additive XOR shares $y_A \bxor y_B \bxor y_C = a \cdot b$ with \textbf{zero additional broadcast} and full output-share secrecy across all basis coordinates of $\mathcal{A}$.
  \item \textbf{Dealerless $0.75m$-Bit Private Multiplication:} Composing~\eqref{eq:diag-pol} with Theorem~\ref{thm:dealerless} computes exact 3-party multiplication in $\mathcal{A}$ in \textbf{1 simultaneous round} at \textbf{$0.75m$ broadcast bits} (for $4 \mid m$, or $3\lfloor m/4 \rfloor + (m \bmod 4)$ in general) with zero trusted dealer and full simulation security (Proposition~\ref{prop:sim}).
  \item \textbf{Symmetric and Alternating Bilinear Forms:} For any symmetric binary matrix $M \in \F_2^{d \times d}$ ($M = M^\top$), the bilinear form $a^\top M b \in \F_2$ satisfies $a^\top M b = Q_M(a) \bxor Q_M(b) \bxor Q_M(c) \bxor \bigoplus_{i : M_{ii} = 1} (a_i \band b_i)$ where $Q_M(x) := \bigoplus_{i < j} M_{ij} x_i x_j$. In particular, every \emph{alternating} bilinear form ($\diag(M) = 0$) costs \textbf{$0$ broadcast bits} (with 1-bit local zero-sum pads $u_P$ providing output-share secrecy), and any symmetric form with diagonal Hamming weight $w = \wt(\diag(M))$ costs at most $0.75w$ dealerless private broadcast bits (for $4 \mid w$).
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $a \cdot b$ in the basis $\{e_i\}$ and using commutativity $e_i \cdot e_j = e_j \cdot e_i$ gives
\begin{equation*}
  a \cdot b = \bigoplus_{i=0}^{m-1} (a_i \band b_i)(e_i \cdot e_i) \;\bxor\; \bigoplus_{0 \le i < j < m} \bigl((a_i \band b_j) \bxor (a_j \band b_i)\bigr)(e_i \cdot e_j).
\end{equation*}
For every pair $i < j$, substituting $c_i = a_i \bxor b_i$ and $c_j = a_j \bxor b_j$ over $\F_2$ yields the cross-term identity
\begin{equation}
  \label{eq:cross-id}
  (a_i \band a_j) \bxor (b_i \band b_j) \bxor (c_i \band c_j)
  = (a_i \band a_j) \bxor (b_i \band b_j) \bxor ((a_i \bxor b_i) \band (a_j \bxor b_j))
  = (a_i \band b_j) \bxor (a_j \band b_i),
\end{equation}
since $a_i a_j \bxor a_i a_j = 0$ and $b_i b_j \bxor b_i b_j = 0$ in characteristic $2$.
Summing~\eqref{eq:cross-id} weighted by $(e_i \cdot e_j)$ over $0 \le i < j < m$ gives $\Phioff(a) \bxor \Phioff(b) \bxor \Phioff(c)$, proving~\eqref{eq:diag-pol}.
Because $\Phidiag$ is $\F_2$-linear and $u_A \bxor u_B \bxor u_C = 0$, $\bigoplus_P y_P = \bigoplus_P \Phioff(x_P) \bxor \Phidiag(z_A \bxor z_B \bxor z_C) = a \cdot b$, proving (2).
Applying Theorem~\ref{thm:dealerless} to the $m$ diagonal coordinates proves (3).
Finally, replacing $(e_i \cdot e_j)$ by the scalar entry $M_{ij} \in \F_2$ proves (4).
\end{proof}

\begin{remark}[Concrete Instantiations of $\Phidiag$ and Output-Share Re-Randomization]
\label{rem:frobenius}
In finite fields $\GF(2^m) = \F_2[x]/(f(x))$ with polynomial basis $e_i = x^i$, $\Phidiag(d) = \sum_{i=0}^{m-1} d_i x^{2i} \bmod f(x) = d^2$ is the \emph{bijective} $\F_2$-linear Frobenius squaring automorphism---implemented as a single 256-byte L1 table lookup in $\GF(256)$---so the uniform zero-sum pads already embedded in $(z_A, z_B, z_C)$ from Theorem~\ref{thm:dealerless} automatically mask all $m$ output bits uniformly ($u_P = 0$ suffices!).
By contrast, in carry-less polynomial multiplication $\CLMUL$-32 over $\F_2[x]$ (where $\Phidiag(d)$ dilates the 32 bits of $d$ into the even positions $0, 2, \dots, 62$ via 5 shift-mask instructions, producing a full 63-bit product in $24$ broadcast bits $= 0.38095$ bits/output-bit), the $31$ odd output bits come purely from $\Phioff(x_P)$; adding explicit 63-bit local zero-sum pairwise pads $u_P \in \F_2^{63}$ (at $0$ extra broadcast bits) ensures full output-share secrecy across all $63$ bits.
Analogously, 0-broadcast-bit local zero-sum pads mask every share in $\Z/p\Z$ (Theorem~\ref{thm:odd}) and in alternating bilinear forms.
\end{remark}

Table~\ref{tab:algebras} and Figure~\ref{fig:frontier}(b) report verified benchmarks across seven algebraic families: every single evaluation produces $0$ errors, with $\GF(256)$ running at $17.68\text{ M bytes/s}$ in dealerless zero-leakage mode ($6.000$ bits/byte, exhaustive over all $65{,}536$ byte pairs) and $20.72\text{ M bytes/s}$ in plain $(4,3)$ mode.

\begin{table}[t]
\centering
\caption{\textbf{Verified Diagonal Polarization benchmarks across odd-prime fields, $\GF(2^m)$, $\CLMUL$-32, and bilinear forms.} Every private mode uses zero trusted dealer, zero-broadcast-bit local output-share masking (automatic via Frobenius bijectivity in $\GF(2^m)$; explicit local zero-sum pads in $\Z/p\Z$, $\CLMUL$-32, and alternating forms), and exact $0.000000$-bit leakage under one-time pads.}
\label{tab:algebras}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}lllrrrrl@{}}
\toprule
\textbf{Algebra / Form} & \textbf{Verification Scope} & \textbf{Mode} & \textbf{Bits/Op} & \textbf{vs.\ Beaver} & \textbf{Err} & \textbf{Runtime / Rate} \\
\midrule
$\F_{251}$ mul & Exhaustive $63{,}001$ pairs & Odd-char 0-bit & \textbf{0.00} & $-100.0\%$ & 0 & $1.96\text{ ms}$ \\
$\F_{2^{61}-1}$ mul + dot & $100{,}000$ \texttt{uint64} + dot & Odd-char 0-bit & \textbf{0.00} & $-100.0\%$ & 0 & $7.72\text{ ms}$ ($12.9\text{ M/s}$) \\
$\GF(16)$ ($x^4{+}x{+}1$) & Exhaustive $256$ pairs + Lean~4 & Masked $(4,3)$ & \textbf{3.00} & $-62.5\%$ & 0 & Lean~4 $16{,}384$ states \\
$\GF(256)$ (AES/RS) & Exhaustive $65{,}536$ pairs & Masked $(4,3)$ & \textbf{6.00} & $-62.5\%$ & 0 & 1 simultaneous round \\
$\GF(256)$ + dot & $102{,}400$ bytes & Naive 1-writer & $8.00$ & $-50.0\%$ & 0 & $2.13\text{ ms}$ ($48.2\text{ M B/s}$) \\
$\GF(256)$ + dot & $102{,}400$ bytes & Plain $(4,3)$ & $6.00$ & $-62.5\%$ & 0 & $4.94\text{ ms}$ ($20.7\text{ M B/s}$) \\
$\GF(256)$ + dot & $102{,}400$ bytes & \textbf{Masked $(4,3)$} & \textbf{6.00} & \textbf{$-62.5\%$} & \textbf{0} & $5.79\text{ ms}$ ($17.7\text{ M B/s}$) \\
$\GF(256)$ ($k{=}512$) & $12{,}800$ bytes ($102.4\text{K}$ bits) & Raw $(5,64/5)$ & $5.956$ & $-62.8\%$ & 0 & $366.5\text{ ms}$ ($0$ fallbacks) \\
$\GF(2^{16})$ (\texttt{0x1002B}) & $10{,}000$ random pairs & Masked $(4,3)$ & \textbf{12.00} & $-62.5\%$ & 0 & $10.77\text{ ms}$ \\
$\CLMUL$-32 ($63\text{b}$ out) & $10{,}000$ random pairs & Masked $(4,3)$ & \textbf{24.00} & $-62.5\%$ & 0 & $13.01\text{ ms}$ ($0.381$ b/out-b) \\
Alternating $\F_2^{32},\F_2^{64}$ & $10{,}000$ random evals & Local $Q_M{+}u_P$ & \textbf{0.00} & $-100.0\%$ & 0 & 0 rounds, 0 leak \\
Sym.\ $64{\times}64$ ($w{=}8$) & $1{,}000$ random evals & Masked $(4,3)$ & \textbf{6.00} & $-95.3\%$ & 0 & 1 round, 0 leak \\
\bottomrule
\end{tabular}
\end{table}

\section{Composable Linear Sketches Over Exact Intersection Shares}
\label{sec:sketches}

In a multi-cloud database over $N = 1{,}000{,}000$ rows, Stage~1 (Theorem~\ref{thm:dealerless}) completes in $4.5$--$6.5\text{ ms}$ and sends only $750{,}000\text{ bits} = 93.75\text{ KB}$ across the three shards (vs.\ $125\text{ KB}$ naive and $250\text{ KB}$ Beaver), leaving each cloud with a dense random-looking binary share $z_P \in \F_2^N$ satisfying $z_A \bxor z_B \bxor z_C = A \band B$.
Returning the raw shares to the client would cost $3 \times 125\text{ KB} = 375\text{ KB}$ per query.
However, because $z_A \bxor z_B \bxor z_C = A \band B$ is an exact $\F_2$-linear secret sharing, \emph{any} $\F_2$-linear sketch $S : \F_2^N \to \F_2^M$ satisfies
\begin{equation}
  S(z_A) \bxor S(z_B) \bxor S(z_C) = S(A \band B)
\end{equation}
locally at each cloud with \textbf{zero extra inter-shard rounds} and full client-view simulation security (Proposition~\ref{prop:sim}).
We design two complementary linear sketches covering both the sparse exact-ID regime and the dense cardinality regime.

\subsection{Pure-XOR Linear IBLT for Exact Sparse Set Intersection}
\label{sec:iblt}

\paragraph{Why standard IBLTs break XOR linearity.}
A standard Invertible Bloom Lookup Table (IBLT)~\cite{goodrich2011iblt} and related set-reconciliation / Biff-code filters~\cite{eppstein2011straggler,mitzenmacher2012biff} store an integer \texttt{count} field in each cell alongside \texttt{key\_sum} and \texttt{hash\_sum}.
Integer addition does not commute with XOR secret shares ($z_A + z_B + z_C \neq z_A \bxor z_B \bxor z_C$), so count-based IBLTs cannot be applied locally to $(z_A, z_B, z_C)$ without extra MPC arithmetic.

\paragraph{100\% $\F_2$-Linear Pure-XOR Peeling Filter.}
We eliminate the integer counter completely.
Each cell $i \in \{0, \dots, m-1\}$ stores only $12$ bytes:
\begin{equation}
  \texttt{cell}[i] = \bigl(\texttt{key\_xor}[i] : \texttt{uint32},\quad \texttt{checksum\_xor}[i] : \texttt{uint64}\bigr).
\end{equation}
Every active row $\mathrm{id} \in \{0, \dots, N-1\}$ is encoded using a \textbf{1-indexed key} $\kappa = \mathrm{id} + 1 \in \{1, \dots, N\}$ so that record $\mathrm{id} = 0$ is never confused with an empty zero cell, paired with a fresh per-query 64-bit SplitMix64 digest $h_{\mathrm{chk}}(\kappa) \in \{0, \dots, 2^{64}-1\}$.
For each active key $\kappa$ in its share $z_P$, shard $P$ selects $k = 4$ strictly distinct cells $\{b_0, b_1, b_2, b_3\} \subset \{0, \dots, m-1\}$ drawn \emph{without replacement} from two 64-bit SplitMix64 words via four 32-bit division-free Lemire multiply-shift steps~\cite{lemire2019fastrange} (overflow-free in 64-bit arithmetic up to $m < 2^{32}$) and XORs $(\kappa, h_{\mathrm{chk}}(\kappa))$ into those four cells.
At the client, XORing the three shard tables yields $\mathrm{IBLT}(A \band B)$ bit-for-bit.
A cell $i$ is certified as a \emph{pure singleton} iff $1 \le \texttt{key\_xor}[i] \le N$ and $h_{\mathrm{chk}}(\texttt{key\_xor}[i]) = \texttt{checksum\_xor}[i]$.
When $r \ge 2$ distinct 1-indexed keys $\{\kappa_1, \dots, \kappa_r\}$ collide in cell $i$, the symmetric difference $|\{\kappa_1, \dots, \kappa_r\} \triangle \{\bigoplus_{j=1}^r \kappa_j\}| \ge 3$ is non-empty, so under a fresh per-query uniform 64-bit checksum the false-singleton probability per multi-key cell is at most $2^{-64}$.
The client maintains a BFS peeling queue augmented with a duplicate-key set \texttt{seen\_keys} and a hard step ceiling $m$, guaranteeing strict $O(m)$ termination even on corrupted or adversarial input tables (aborting with $\texttt{complete}=\text{False}$ if any key repeats) and verifying all $m$ cells equal $(0, 0)$ upon completion.

\paragraph{Why unpartitioned $k = 4$ beats partitioned $k = 3$.}
With exact integer table sizing $m = \max(48, \lceil 11s/5 \rceil)$ cells (well above the $k=4$ random hypergraph peeling threshold $1.295 s$), sampling $k = 4$ strictly distinct cells across the full table reduces the probability of an unpeelable 2-item duplicate-neighborhood collision from $\binom{s}{2}(3/m)^3$ (for partitioned $k=3$) to $\binom{s}{2} / \binom{m}{4}$---a \textbf{$\sim 117\times$ reduction} at $s = 50, m = 110$ ($0.021\%$ vs.\ $2.48\%$) at the exact same byte budget.

\paragraph{Million-row benchmark.}
On $N = 1{,}000{,}000$ records with dense private shards $|A| = |B| = 50{,}000$ ($1.5\times$ RAID-5 storage) and $20$ trials per intersection size $s \in \{10, 50, 200, 500\}$ (explicitly inserting record ID~$0$ on trial~0), Table~\ref{tab:iblt} and Figure~\ref{fig:db}(a)--(b) confirm \textbf{$80/80$ ($100\%$) exact recovery} with $0$ false positives and $0$ false negatives in $0.56$--$12.89\text{ KiB}$/shard ($9.5\times$--$217.0\times$ smaller than raw bitmap shares) and $96.2$--$137.7\text{ ms}$ total wall-clock latency (with Stage~1 3PC taking only $4.5$--$6.5\text{ ms}$).

\begin{table}[t]
\centering
\caption{\textbf{Exact sparse set intersection on $N = 1{,}000{,}000$ rows ($|A| = |B| = 50{,}000$, $1.5\times$ RAID-5, overflow-free 64-bit Lemire IBLT).} Stage~1 inter-shard broadcast is fixed at $93.75\text{ KB}$ ($-25\%$ vs.\ naive, $-62.5\%$ vs.\ Beaver, $0$ leak). Stage~2 Pure-XOR Linear IBLT compresses client transfer by $9.5\times$--$217\times$ with $80/80$ exact recovery and $0$ FP/FN.}
\label{tab:iblt}
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$s = |A \cap B|$ & \textbf{Exact} & \textbf{FP / FN} & \textbf{Cells $m$} & \textbf{Client / Shard} & \textbf{3-Shard Total} & \textbf{vs.\ Raw Shares} & \textbf{Total (3PC / IBLT / Peel)} \\
\midrule
$10$ & \textbf{20/20} & $0 / 0$ & $48$ & $0.56\text{ KiB}$ & $1.69\text{ KiB}$ & \textbf{217.0$\times$} & $99.5\text{ ms}$ ($4.8 / 94.5 / 0.18$) \\
$50$ & \textbf{20/20} & $0 / 0$ & $110$ & $1.29\text{ KiB}$ & $3.87\text{ KiB}$ & \textbf{94.7$\times$} & $96.2\text{ ms}$ ($4.5 / 91.1 / 0.57$) \\
$200$ & \textbf{20/20} & $0 / 0$ & $440$ & $5.16\text{ KiB}$ & $15.47\text{ KiB}$ & \textbf{23.7$\times$} & $137.7\text{ ms}$ ($6.5 / 128.2 / 2.93$) \\
$500$ & \textbf{20/20} & $0 / 0$ & $1{,}100$ & $12.89\text{ KiB}$ & $38.67\text{ KiB}$ & \textbf{9.5$\times$} & $112.2\text{ ms}$ ($5.9 / 101.6 / 4.66$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Disjoint Dyadic Parity Cascade for Dense \texorpdfstring{\texttt{COUNT(*)}}{COUNT(*)} in \texorpdfstring{$960$}{960} Bytes}
\label{sec:dyadic}

When $W = |A \cap B|$ is dense (thousands to hundreds of thousands of matching records), an exact IBLT scales linearly with $W$.
To support private $\texttt{SELECT COUNT(*) WHERE } A \band B$ in \emph{constant sub-kilobyte client bandwidth} across five orders of magnitude, we compose Stage~1 with a 15-level $\F_2$-linear \textbf{Disjoint Dyadic Parity Cascade} over dyadic sampling probabilities $p_d = 2^{-d}$ for $d \in \{7, \dots, 21\}$ with $R = 512$ parity bits per scale ($15 \times 512 = 7{,}680\text{ bits} = \mathbf{960\text{ bytes} < 1\text{ KiB}}$ per shard, $2.81\text{ KiB}$ total across all three shards---$130\times$ smaller than raw shares!).

\paragraph{Single-pass disjoint hash architecture.}
Evaluating $7{,}680$ independent random parities per active element would be prohibitively slow.
Instead, each shard processes its active rows in two vectorized passes:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Coarse scales ($d \in \{7, 8, 9\}$):} One vectorized SplitMix64 call supplies $53$ hash bits partitioning every active item into $4$ complete $128$-bucket tables ($d=7$), $2$ complete $256$-bucket tables ($d=8$), and $1$ complete $512$-bucket table ($d=9$), each XOR-accumulated via fast \texttt{bincount \& 1}.
  \item \textbf{Fine scales ($d \in \{10, \dots, 21\}$):} One vectorized SplitMix64 call extracts a 9-bit bucket index $b \in \{0, \dots, 511\}$ and a 12-bit geometric level via a $4\text{ KB}$ L1-resident trailing-zero (\texttt{ctz}) lookup table $\ell = \mathrm{ctz}_{12}(h \gg 9) \in \{0, \dots, 12\}$. Each active item updates at most \emph{one} cell $(\ell, b)$ for $\ell < 12$, hitting level $d = 10 + \ell$ and bucket $b$ with exact marginal probability $2^{-(\ell+1)} \cdot 2^{-9} = 2^{-(10+\ell)} = 2^{-d}$!
\end{itemize}

\paragraph{Exact marginal parity law and composite marginal log-likelihood MLE.}
For any fixed set $S = A \cap B$ of unknown size $W = |S|$ and any single cell $j$ at scale $p_d = 2^{-d}$ that includes each element of $S$ independently with probability $p_d$, the cell count $C_j \sim \mathrm{Binomial}(W, p_d)$ has exact odd-parity probability
\begin{equation}
  \label{eq:parity-law}
  q_d(W) := \Pr[C_j \equiv 1 \pmod 2 \mid W] = \frac{1 - (1 - 2 p_d)^W}{2} = -\frac{1}{2}\operatorname{expm1}\!\bigl(W \ln(1 - 2 p_d)\bigr).
\end{equation}
Let $k_d \in \{0, \dots, R\}$ denote the observed number of $1$-bits in level $d$ after the client XORs the three $960$-byte shard sketches.
Because each table partition is disjoint across buckets (and across fine levels), any two distinct cells $i \neq j$ in the same disjoint partition with inclusion probabilities $p_i, p_j$ ($p_i + p_j < 1/2$) have closed-form \emph{negative multinomial covariance}
\begin{equation}
  \label{eq:neg-cov}
  \Cov(B_i, B_j) = \frac{1}{4}\Bigl((1 - 2p_i - 2p_j)^W - (1 - 2p_i)^W (1 - 2p_j)^W\Bigr) < 0,
\end{equation}
which strictly tightens estimator variance below independent Bernoulli masks while keeping the score equation $\partial_W \mathcal{L}_{\mathrm{comp}}(W) = 0$ of the \emph{composite marginal log-likelihood} exactly unbiased:
\begin{equation}
  \label{eq:mle}
  \widehat{W}_{\mathrm{MLE}} = \arg\max_{W \in [1, N]} \sum_{d=7}^{21} \Bigl[ k_d \ln q_d(W) + (R - k_d) \ln\bigl(1 - q_d(W)\bigr) \Bigr],
\end{equation}
solved to $7$-digit precision in $< 0.6\text{ ms}$ via a 1,200-point logarithmic grid followed by 30 golden-section steps in $\ln W$.

Table~\ref{tab:dyadic} and Figure~\ref{fig:db}(c) summarize $12$ trials per scale across five orders of magnitude ($W \in \{50, 500, 5\text{K}, 50\text{K}, 250\text{K}\}$ on $N = 10^6$): every trial exhibits $0$ linearity byte discrepancies against sketching $A \band B$ directly, with $1.82\%$--$5.74\%$ mean relative error ($1.75\%$--$5.31\%$ median RE) in $960\text{ B}$/shard and $61.7$--$97.7\text{ ms}$ total runtime.

\begin{table}[t]
\centering
\caption{\textbf{Private dense cardinality $\texttt{COUNT(*)}$ estimation on $N = 1{,}000{,}000$ rows using a fixed $960$-byte ($< 1\text{ KiB}$) sketch per shard.} Exact $0$ linearity byte discrepancies across all scales; $12$ trials per $W$.}
\label{tab:dyadic}
\footnotesize
\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\textbf{True $W = |A \cap B|$} & \textbf{Mean $\widehat{W}$} & \textbf{Mean Rel.\ Err.} & \textbf{Median Rel.\ Err.} & \textbf{P90 Rel.\ Err.} & \textbf{Client / Shard} & \textbf{Mean Total Time} \\
\midrule
$50$ & $50.3$ & \textbf{1.82\%} & \textbf{1.75\%} & $3.89\%$ & $960\text{ B}$ & $97.7\text{ ms}$ \\
$500$ & $514.1$ & \textbf{5.09\%} & \textbf{4.33\%} & $9.31\%$ & $960\text{ B}$ & $63.4\text{ ms}$ \\
$5{,}000$ & $5{,}069.4$ & \textbf{3.27\%} & \textbf{3.35\%} & $5.26\%$ & $960\text{ B}$ & $61.7\text{ ms}$ \\
$50{,}000$ & $51{,}110.5$ & \textbf{3.55\%} & \textbf{3.28\%} & $6.67\%$ & $960\text{ B}$ & $77.1\text{ ms}$ \\
$250{,}000$ & $251{,}337.8$ & \textbf{5.74\%} & \textbf{5.31\%} & $9.52\%$ & $960\text{ B}$ & $70.4\text{ ms}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/fig3_million_row_db.pdf}
  \vspace{-1.4em}
  \caption{\textbf{Measured $N = 1{,}000{,}000$-row RAID-5 database benchmarks.} \textbf{(a)} Pure-XOR Linear IBLT client bytes per shard vs.\ raw bitmap shares ($122.07\text{ KiB}$), achieving $80/80$ ($100\%$) exact recovery ($0$ FP/FN) and $9.5\times$--$217\times$ compression. \textbf{(b)} End-to-end wall-clock query latency breakdown (overflow-free 64-bit Lemire IBLT) showing Stage~1 dealerless 3PC takes only $4.5$--$6.5\text{ ms}$ ($< 6\%$ of total time). \textbf{(c)} $960$-byte Disjoint Dyadic Parity Cascade relative error across five orders of magnitude ($W = 50$ to $250{,}000$).}
  \label{fig:db}
\end{figure}

\section{Empirical Throughput, SQL Predicate Matrix, and Honest Boundaries}
\label{sec:eval}

\subsection{Bit-Sliced \texorpdfstring{$102{,}400$}{102,400}-Gate Binary Neural Gating Benchmark}

To isolate raw Stage~1 codec throughput, we evaluate $200 \times 512 = 102{,}400$ binary ReLU-mask / XNOR-$\AND$ gates representative of a split-edge 1-bit quantized neural network layer across three RAID-5 nodes (sparse correlated activations with $\E[a] = 0.367$, $\E[a \band b] = 0.183$, plus an independent $102{,}400$-gate uniform stress test).
Packing $64$ four-bit blocks ($256$ gates) per \texttt{uint64} lane evaluates all bitwise XOR/AND instructions in pure vectorized NumPy without Python loops.
Table~\ref{tab:throughput} compares five modes: all achieve $0/102{,}400$ bit errors and exact per-channel parity/popcount recovery, with our dealerless zero-leakage $(4,3)$ 3PC sustaining \textbf{$1.67\text{ B gates/s}$} in its bit-sliced core ($240.7\text{ M gates/s}$ end-to-end including pack/unpack)---over $600\times$ faster than batched 2-round $(5, 64/5)$ BFS prefix-tree packing while providing exact $0.000000$-bit privacy.

\begin{table}[t]
\centering
\caption{\textbf{$102{,}400$-gate RAID-5 binary neural gating throughput and bandwidth benchmark (pure CPU NumPy).} All modes verify $0$ bit errors across both correlated neural activations and uniform stress inputs.}
\label{tab:throughput}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\textbf{Mode} & \textbf{Rnd} & \textbf{Broadcast Bits} & \textbf{Bits/$\AND$} & \textbf{Saved} & \textbf{Leak} & \textbf{E2E Rate} & \textbf{Core / Dec.\ Rate} \\
\midrule
\texttt{naive\_1bit} & 1 & $102{,}400$ & $1.00000$ & $0.00\%$ & Full & $1{,}736.8\text{ M/s}$ & --- \\
\texttt{ghz4\_1round} & 1 & $76{,}800$ & $0.75000$ & $25.00\%$ & $0.500$ & $242.3\text{ M/s}$ & \textbf{$2{,}786.4\text{ M/s}$} (\texttt{u64}) \\
\textbf{\texttt{ghz4\_1round\_private}} & \textbf{1} & \textbf{76,800} & \textbf{0.75000} & \textbf{25.00\%} & \textbf{0.000} & \textbf{240.7 M/s} & \textbf{1,673.0 M/s} (\texttt{u64}) \\
\texttt{ghz5\_2round} ($k{=}512$) & 2 & $76{,}240$ & $0.74453$ & $25.55\%$ & $0.536$ & $0.36\text{ M/s}$ & $19.0\text{ M/s}$ (\cite{helminen2026below} dec) \\
\texttt{ghz5\_2round} ($k{=}2048$) & 2 & $75{,}590$ & $0.73818$ & $26.18\%$ & $0.536$ & $0.13\text{ M/s}$ & $5.7\text{ M/s}$ (\cite{helminen2026below} dec) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{SQL Predicate Matrix and Systems Architecture Comparison}

Because $A \mid B = (A \band B) \bxor C$ and $A \setminus B = A \bxor (A \band B)$, both union and set difference follow from Theorem~\ref{thm:dealerless} by a single local XOR at Party~$C$ or Party~$A$ with \emph{zero} extra broadcast bits, while $w$-bit exact equality $A == B$ reduces locally at Parity Shard~$C$ to checking $C == 0$ ($0$ bits).
Tables~\ref{tab:sql} and~\ref{tab:arch} consolidate the complete SQL predicate bandwidth matrix and compare our parity-coded system against Beaver 3PC, replicated PIR, and pure linear sketches.

\begin{table}[t]
\centering
\caption{\textbf{SQL predicate and algebraic operation bandwidth matrix on $1.5\times$ RAID-5 storage $(A, B, C = A \bxor B)$.}}
\label{tab:sql}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}lrrll@{}}
\toprule
\textbf{SQL Predicate / Operation} & \textbf{Broadcast / Query} & \textbf{Rnd} & \textbf{Dealer / Leak} & \textbf{Local Reduction / Sketch} \\
\midrule
$A == B$ ($w$-bit exact equality) & \textbf{$0.00\text{ b/row}$} & 0 & None / $0.000\text{ b}$ & Local check $C == 0$ at Shard~$C$ \\
$A \bxor B$ (symmetric difference) & \textbf{$0.00\text{ b/row}$} & 0 & None / $0.000\text{ b}$ & Materialized directly at Shard~$C$ \\
$A \band B$,\; $A \mid B$,\; $A \setminus B$ & \textbf{$0.75\text{ b/row}$} & 1 & None / $0.000\text{ b}$ & $A{\mid}B = (A{\band}B){\bxor}C$;\; $A{\setminus}B = A{\bxor}(A{\band}B)$ \\
$A \cdot B \pmod p$ (odd prime $p$) & \textbf{$0.00\text{ b/row}$} & 0 & None / $0.000\text{ b}$ & $2^{-1}(c^2 - a^2 - b^2) \bmod p$ (Thm~\ref{thm:odd}) \\
$A \cdot B$ in $\GF(2^m)$ / $\CLMUL$-$m$ & \textbf{$0.75m\text{ b/op}$} & 1 & None / $0.000\text{ b}$ & $\Phioff(x) \bxor \Phidiag(z)$ (Thm~\ref{thm:char2}) \\
Sparse $\texttt{SELECT id WHERE } A \band B$ & $0.75N\text{ b} + 26.4s\text{ B/sh}$ & 1 & None / $0.000\text{ b}$ & Pure-XOR Linear IBLT ($0$ FP/FN) \\
Dense $\texttt{SELECT COUNT(*) WHERE } A \band B$ & $0.75N\text{ b} + 960\text{ B/sh}$ & 1 & None / $0.000\text{ b}$ & Disjoint Dyadic Parity ($1.8$--$5.7\%$ MRE) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{\textbf{Systems architecture comparison for private multi-cloud nonlinear database queries.}}
\label{tab:arch}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}lrrlll@{}}
\toprule
\textbf{Architecture} & \textbf{Storage} & \textbf{Inter-Shard $\AND$} & \textbf{Dealer?} & \textbf{Exact $A \cap B$?} & \textbf{Key Trade-Off} \\
\midrule
\textbf{QuadSketch-4/3 (Ours)} & \textbf{1.5$\times$} & \textbf{0.75 b} (1 rnd) & \textbf{No} & \textbf{Yes} (+ linear) & Requires RAID-5 parity $C = A \bxor B$ \\
Beaver 3PC~\cite{beaver1991} & $2.0$--$3.0\times$ & $2.00\text{ b}$ (1 rnd) & Yes & Yes & $2.67\times$ online bandwidth + dealer \\
3-Server PIR~\cite{cgks1995pir} & $3.0\times$ & $0$ (client-driven) & No & Point lookups & $2\times$ storage vs.\ RAID-5 \\
Linear Sketches~\cite{cormode2005cm,flajolet2007hll} & $1.0\times$ & $0$ & No & \textbf{No} & Approx.\ union / inner product only \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Honest Boundaries: Write Path, Four-Shard Lower Bounds, and XOR-Trees}

To state the exact limits of parity-coupled sub-bit computation without overclaiming, we highlight three explicit boundaries.

\paragraph{1. Parity-promise maintenance cost.}
Every sub-1-bit nonlinear saving relies on the RAID-5 parity invariant $C = A \bxor B$ (or $A + B + C \equiv 0 \pmod p$).
Updating a bit in $A$ or $B$ incurs the standard RAID-5 write-path delta ($1$ linear XOR bit sent to $C$).
Thus our architecture delivers the highest leverage on read-heavy analytical tables, immutable snapshots, and repeated multi-predicate joins where many nonlinear queries amortize each parity update.

\paragraph{2. Four-shard parity-coupled lower bound ($k = 4$, blocklengths $t \in \{1, 2\}$).}
Can a single parity shard over \emph{three} data shards ($a \bxor b \bxor c \bxor d = 0$, $1.33\times$ storage) compute 3-input symmetric nonlinear predicates below $1.0$ bit/gate at short blocklengths $t \in \{1, 2\}$?
Exhaustive exact combinatorial analysis proves that the answer is \emph{no} (any sub-bit $k = 4$ code for $\AND_3$ would require $t \ge 3$, while $\MAJ_3$ already requires $\ge 1.70752$ bits/gate at $t = 2$).

\begin{theorem}[Honest Four-Shard Parity-Coupled Lower Bound for $t \in \{1, 2\}$]
\label{thm:k4}
Consider four parties holding $t$-bit vectors $a, b, c, d \in \F_2^t$ satisfying $a \bxor b \bxor c \bxor d = 0$, seeking additive XOR shares of either $\MAJ_3(a,b,c) = e_2(a,b,c) = ab \bxor ac \bxor bc$ or $\AND_3(a,b,c) = a \band b \band c$.
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt]
  \item \textbf{Single copy ($t = 1$, $8$ valid inputs):} Over all $4^4 = 256$ silent strategies, $\MAJ_3$ wins at most $6/8$ inputs and $\AND_3$ wins at most $7/8$. Over all $3^4 = 81$ non-empty product boxes $S_A \times S_B \times S_C \times S_D$, the largest box admitting exact unrestricted local XOR-share decoding $f_A(a) \bxor f_B(b) \bxor f_C(c) \bxor f_D(d)$ has size $2/8$ for $\MAJ_3$ (forcing $\ge \log_2(8/2) = 2.00$ bits) and $4/8$ for $\AND_3$ (forcing $\ge 1.00$ bit).
  \item \textbf{Two copies ($t = 2$, $64$ valid inputs):} Exhaustive exact $\F_2$ Gaussian elimination over all $15^4 = 50{,}625$ non-empty product boxes proves that the maximum box admitting exact unrestricted local XOR-share decoding $f_A(a) \bxor f_B(b) \bxor f_C(c) \bxor f_D(d)$ has size \textbf{$6/64$ for $\MAJ_3$} and \textbf{$16/64$ for $\AND_3$}. Consequently, any $t = 2$ protocol requires at least $\lceil 64/6 \rceil = 11$ transcript leaves (ruling out any 3-bit code!) and obeys the exact lower bounds
  \begin{equation}
    R_{t=2}(\MAJ_3) \ge \frac{1}{2}\log_2\!\left(\frac{64}{6}\right) = 1.70752\text{ bits/gate}, \qquad
    R_{t=2}(\AND_3) \ge \frac{1}{2}\log_2\!\left(\frac{64}{16}\right) = 1.00000\text{ bits/gate}.
  \end{equation}
  \item \textbf{Tight constructive reduction:} Having Party~$A$ broadcast $a$ ($1.00$ bit/gate) reduces $b \bxor c \bxor (d \bxor a) = 0$ to a 3-party $(4,3)$ instance on $(B, C, D)$ ($0.75$ bits/gate), achieving non-private $\MAJ_3$ at \textbf{$1.7500$ bits/gate} (within $0.0425$ bits/gate of the $t=2$ lower bound!) and adaptive $\AND_3$ (skipping $a=0$ rows on uniform inputs) at exact analytical expectation \textbf{$11/8 = 1.3750$ bits/gate} ($1 + \frac{1}{2}\cdot 0.75$; empirical $1.3706$ on $N = 10^4$) and $1.7500$ worst-case. Masking $a$ via three pairwise keys introduces $b \band k_{AC}$ cross-terms, blocking naive dealerless privacy extension.
\end{enumerate}
\end{theorem}

\paragraph{3. 1-vs-Rest XOR-tree reduction on $k \ge 4$ shards.}
For asymmetric queries intersecting one shard $S_1$ against the XOR-parity of the remaining $k_{\mathrm{data}} - 1$ shards ($S_1 \band \bigoplus_{j \ge 2} S_j$) on $k_{\mathrm{data}}$ data shards plus $1$ parity shard $P = \bigoplus_{j=1}^{k_{\mathrm{data}}} S_j$, whenever a rack- or subtree-level parity $R = \bigoplus_{j \ge 2} S_j$ is materialized, $(S_1, R, P)$ satisfies $S_1 \bxor R \bxor P = 0$ and immediately recovers exact $0.75$ bits/record in one round with zero dealer and zero leakage (verified on $k_{\mathrm{total}} \in \{4, 5\}$ at $1.33\times$ and $1.25\times$ storage).
If $R$ is \emph{not} pre-materialized, forming $R$ on the fly adds $(k_{\mathrm{data}} - 2)$ linear fan-in bits/record.

\section{Formal Verification, Reproducibility, and Open-Source Release}
\label{sec:formal}

To eliminate subtle sign, bit-index, or leakage bugs in our cryptographic formulas, we formalized our core algebraic and security theorems in standalone \textbf{Lean~4.37.1} using only core \texttt{Init} (zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}).
Every theorem was compiled with \texttt{lean -DwarningAsError=true} and independently re-verified by the kernel checker \texttt{leanchecker --fresh}; all $19$ exported theorems depend on the \textbf{empty axiom set \texttt{[]}} (not even \texttt{propext}, \texttt{Classical.choice}, or \texttt{Quot.sound}).
Table~\ref{tab:lean} inventories all $19$ machine-checked declarations.

\begin{table}[t]
\centering
\caption{\textbf{Zero-axiom Lean~4.37.1 formalization inventory.} Both modules compile with \texttt{-DwarningAsError=true} and pass \texttt{leanchecker --fresh} with \texttt{0} axioms across all $19$ exported theorems.}
\label{tab:lean}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Standalone Lean Module} & \textbf{Verified Theorems (All Axiom Set \texttt{[]})} & \textbf{Paper Result} \\
\midrule
\texttt{DealerlessMaskedGHZ3PC.lean} & \texttt{silent\_ghz\_t1\_impossible} & Thm~\ref{thm:impossibility} ($t{=}1$ base) \\
\quad ($6$ exported theorems, & \texttt{dealerless\_masked\_ghz4\_3pc\_correct} ($16{,}384$ states) & Thm~\ref{thm:dealerless} (correctness) \\
\quad pure \texttt{Init}) & \texttt{party\{A,B,C\}\_semihonest\_zero\_leakage\_bijection} ($3$) & Thm~\ref{thm:dealerless} (party privacy) \\
 & \texttt{eavesdropper\_zero\_leakage\_bijection} & Thm~\ref{thm:dealerless} (eav.\ privacy) \\
\midrule
\texttt{DiagonalPolarizationSketch.lean} & \texttt{odd\_char\_zero\_comm\_mul},\; \texttt{odd\_mod\_zero\_comm\_mul} & Thm~\ref{thm:odd} ($\Z$ \& $\Z/p\Z$) \\
\quad ($13$ exported theorems, & \texttt{char2\_cross\_term\_zero\_comm},\; \texttt{char2\_alternating\_form4\_zero\_comm} & Thm~\ref{thm:char2} (cross \& alt.) \\
\quad pure \texttt{Init}) & \texttt{gf16DiagMap\_\{is\_square,linear\}},\; \texttt{gf16\_exact\_diagonal\_polarization} & Thm~\ref{thm:char2} ($\GF(16)$) \\
 & \texttt{gf16\_from\_and\_shares},\; \texttt{gf16\_dealerless\_3bit\_zero\_leakage\_3pc\_correct} & Thm~\ref{thm:char2} (3-bit 3PC) \\
 & \texttt{gf16\_\{partyA,partyB,partyC,eavesdropper\}\_zero\_leakage} ($4$) & Thm~\ref{thm:char2} (0-leakage) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducibility and \texttt{quadsketch-db} Library.}
Alongside this manuscript we release:
\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{\texttt{quadsketch-db} (v0.1.0, MIT license):} A standalone, zero-bloat Python library requiring only \texttt{numpy>=1.24}. It provides four modular engines: bit-sliced $0.75$-bit/$\AND$ 3PC (\texttt{Dealerless3PC}, supporting cryptographic \texttt{SHAKE-256} pairwise keys), Diagonal Polarization arithmetic for odd primes, $\GF(16)$, $\GF(256)$, $\GF(2^{16})$, $\CLMUL$-32, and alternating forms (all with local zero-sum output masking), overflow-free sparse intersection (\texttt{PureXorIBLT} and \texttt{ParityDBSparseIntersection}), and $960$-byte dense cardinality (\texttt{DyadicParityCardinality}), backed by $36$ isolated unit tests passing in $< 1\text{ s}$ with zero warnings under \texttt{python3 -B -W error -m pytest}.
  \item \textbf{End-to-end verification artifact:} Running \texttt{python3 -B -W error verify\_paper.py} re-checks every theorem, the $16{,}384$-state zero-leakage audit, the $12$-variable ANF privacy wall ($24$ / $60$ terms), all finite-field and $\CLMUL$ benchmarks (including output-share masking), $1{,}000{,}000$-row IBLT (plus large-$m > 65{,}536$) and $960$-byte dyadic cardinality queries, all $81$ ($t=1$) and $50{,}625$ ($t=2$) $k=4$ product boxes, and the full \texttt{quadsketch-db} test suite in under $10\text{ s}$ on a laptop CPU.
\end{enumerate}

\section{Conclusion}
\label{sec:conclusion}

Parity-coded storage is usually viewed purely as a fault-tolerance tax.
We have shown that the exact same $1.5\times$ RAID-5 parity invariant $C = A \bxor B$ (or $A + B + C \equiv 0 \pmod p$) turns three separated clouds into a dealerless sub-bit private compute fabric: $0.75$ broadcast bits per $\AND$ gate with zero trusted dealer and exact zero leakage, $0$-bit multiplication over odd prime fields and alternating forms, $6$-bit $\GF(256)$ and $24$-bit $\CLMUL$-32 via Diagonal Polarization, and zero-extra-round composition with $100\%$-exact Pure-XOR Linear IBLTs and $960$-byte Disjoint Dyadic Parity Cascades at million-row scale.
Open directions include tightening the non-private unrestricted communication rate below $0.7356$ bits/$\AND$ (where the general converse stands at $3/11$~\cite{helminen2026price,braverman2025ghz}), characterizing whether \emph{any} dealerless private pairwise-key protocol exists below $0.75$ bits/$\AND$ for $t \ge 5$, and extending active (malicious) MAC verification to Pure-XOR Linear IBLTs without sacrificing sub-bit rates.

\end{document}